\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The zero-temperature Edwards--Anderson model on strips and cylinders},pdfauthor={Yan Ru Pei},pdfsubject={MSC 2020: 82B44, 60K35, 82D30},pdfkeywords={Edwards--Anderson model, spin glass, ground states, strips and cylinders, disorder chaos, boundary sensitivity, central limit theorem}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thmx}{Theorem}

\newtheorem*{thmDp}{Theorem D$'$}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\Sb}{\mathbb S}
\newcommand{\sat}{\mathrm{sat}}
\newcommand{\Wl}{\mathcal W}
\newcommand{\Hc}{\mathcal H}
\newcommand{\Ev}{\mathcal E}
\newcommand{\GS}{\mathcal G}
\newcommand{\Tc}{\mathcal T}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\esssup}{\operatorname{ess\,sup}}
\newcommand{\essinf}{\operatorname{ess\,inf}}
\newcommand{\dd}{\mathrm d}
\newcommand{\hA}{\textup{(A)}}
\newcommand{\hH}{\textup{(H)}}
\newcommand{\hR}{\textup{(R)}}
\newcommand{\hG}{\textup{(G)}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{The zero-temperature Edwards--Anderson model\\ on strips and cylinders}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24145214}{doi:10.5281/zenodo.24145214}}

\begin{document}
\maketitle

\begin{abstract}
We study ground states of the Edwards--Anderson spin glass on strips and cylinders $\Z\times\Lambda$, where $\Lambda$ is a finite connected graph and the couplings are i.i.d.
If the coupling law is atomless and either charges $(0,\infty)$ or $\Lambda$ is bipartite, or if it is atomless with $\esssup|J|/\essinf|J|>|E(\Lambda)|+|\Lambda|+1$, then almost surely the strip has exactly one ground-state pair.
Its satisfaction field is a finitary factor of the couplings, with an exponential tail on the coding radius in the first case, and finite-volume ground states with free, periodic or disorder-independent end conditions converge to it in satisfaction.
For laws with a bounded density that is bounded below by a positive constant near $0$, the probability that the satisfaction of a horizontal edge at the centre of a box of half-length $L$ depends on the end condition lies between $c/L$ and $C/L$; thus the order $1/L$ of Chatterjee's lower bound for this boundary sensitivity, proved for boxes in dimension at least two, is sharp on strips.
For symmetric atomless laws, Chatterjee's argument run on a ring gives the lower bound $1/(384L)$.
In the first case the bond overlap tends to one as the perturbation of the couplings vanishes, so the strip analogue of Chatterjee's question on bond chaos in the stronger sense has a negative answer.
For laws with a density as above, the site overlap with free ends is chaotic under resampling exactly when $pL\to\infty$; under the Gaussian Ornstein--Uhlenbeck perturbation it is chaotic as soon as $pL^2\to\infty$.
In the first case, and if the couplings have finite variance, the ground-state energy satisfies a central limit theorem with positive variance.
So does the zero-temperature free-to-fixed face correction of Wang, Zhu and Chueng; this is the zero-temperature case of a central limit theorem they list as a next step.
The proofs reduce the strip to a one-dimensional chain: blocks on which all couplings lie in a short window (under the ratio condition, a single column with a dominant spanning tree) fix the configuration on a column, up to sign, in every ground state, and between two such forced columns the ground state is decided by a single effective coupling.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Edwards--Anderson (EA) model on a graph $G=(V,E)$ with couplings $J=(J_e)_{e\in E}$ has the formal Hamiltonian $H(\sigma)=-\sum_{xy\in E}J_{xy}\sigma_x\sigma_y$, $\sigma\in\{-1,1\}^V$.
On an infinite graph, a \emph{ground state} is a configuration whose energy cannot be lowered by flipping finitely many spins \cite[eq.~(2)]{AD}; ground states come in pairs $\pm\sigma$.
Whether the EA model on $\Z^d$, $d\ge2$, with i.i.d.\ continuous couplings has a unique ground-state pair is a central open problem.
On the chain $\Z$ it does: the two ground states are determined by $\sigma_x\sigma_y=\sgn J_{xy}$ \cite[p.~3]{AD}.
Chatterjee \cite{Ch} recently proved several zero-temperature signatures of glassy behaviour for Gaussian couplings in finite boxes of arbitrary dimension.
Two of them concern us: the site overlap between the ground states before and after a perturbation of size $p$ is close to zero once $p$ is large compared with the inverse system size \cite[Thm.~1 and Cor.~1, p.~4]{Ch}, and in dimension $d\ge2$ the probability that a nearest-neighbour spin product at the centre of a box of side $L$ depends on the boundary condition is at least $1/(32L)$ \cite[Thm.~7, p.~9]{Ch}.
He also asked whether the bond overlap is chaotic in the stronger sense (see Section~\ref{sec:literature}) \cite[p.~10]{Ch}.

This paper studies the model on strips and cylinders $\Z\times\Lambda$, with $\Lambda$ a finite connected graph.
These graphs contain cycles as soon as $\Lambda$ has an edge, so they are frustrated when the couplings take both signs, but they are quasi-one-dimensional.
Under conditions on the coupling law stated in Section~\ref{sec:setting}, we prove that the strip has a unique ground-state pair, whose satisfaction field is a finitary factor of the couplings; that, for laws with a bounded density bounded below near $0$ (hypothesis (G) below), the boundary sensitivity of Chatterjee's Theorem~7 has order exactly $1/L$ there; that the bond overlap is continuous at zero perturbation while, for such laws, the site overlap with free ends is chaotic; and that the ground-state energy satisfies a central limit theorem, as does the zero-temperature free-to-fixed face correction of Wang, Zhu and Chueng \cite{WZC}.
On strips, then, several of the signatures in \cite{Ch} coexist with a unique ground-state pair, and the strip analogue of Chatterjee's bond-chaos question has a negative answer.

\subsection{Setting}\label{sec:setting}

Let $\Lambda$ be a finite connected graph with vertex set $\Lambda$ and edge set $E(\Lambda)$, and put $k:=|\Lambda|\ge1$.
The \emph{strip} is the graph $\Sb:=\Z\times\Lambda$ with \emph{horizontal edges} $h_{x,v}:=\{(x,v),(x+1,v)\}$ ($x\in\Z$, $v\in\Lambda$) and \emph{column edges} $\{(x,u),(x,v)\}$ ($x\in\Z$, $uv\in E(\Lambda)$).
Ladders ($\Lambda$ an edge), strips of width $k$ ($\Lambda$ a path), cylinders ($\Lambda$ a cycle) and slabs $\Z\times\{1,\dots,m\}^{d-1}$ are examples.
The \emph{column} at $x$ is $C_x:=\{x\}\times\Lambda$.
The couplings $(J_e)_{e\in E(\Sb)}$ are i.i.d.\ with law $\mu$.
For a configuration $\sigma$ and an edge $e=xy$ we write $\sigma_e:=\sigma_x\sigma_y$; the edge is \emph{satisfied} if $J_e\sigma_e>0$, and $\sat_e(\sigma):=\1\{J_e\sigma_e>0\}$.
For a finite set $A$ of sites, $\partial A$ is the set of edges with exactly one endpoint in $A$, and $\sigma^A$ is $\sigma$ with the spins in $A$ flipped, so that
\begin{equation}\label{eq:flip}
H(\sigma^A)-H(\sigma)=2\sum_{e\in\partial A}J_e\sigma_e .
\end{equation}
Following \cite[eq.~(2)]{AD}, the set of ground states is
\begin{equation}\label{eq:GS}
\GS(J):=\Big\{\sigma\in\{-1,1\}^{\Sb}:\ \sum_{e\in\partial A}J_e\sigma_e\ge0\ \text{for every finite }A\subset\Sb\Big\}.
\end{equation}

\emph{Finite volumes.}
For $L\ge1$ let $V_L:=\{-L,\dots,L\}\times\Lambda$ with \emph{end columns} $B_L:=C_{-L}\cup C_L$, and $H_{V}(\sigma):=-\sum_{e\in E(V)}J_e\sigma_e$, where $E(V)$ is the set of edges with both endpoints in $V$.
For an \emph{end condition} $\gamma\in\{-1,1\}^{B_L}$, $\sigma^\gamma$ is the minimizer of $H_{V_L}$ among configurations equal to $\gamma$ on $B_L$; with \emph{free ends} we minimize over all configurations.
The \emph{ring} $R_N:=(\Z/N\Z)\times\Lambda$ has its columns identified with $\{-\lfloor N/2\rfloor,\dots,\lceil N/2\rceil-1\}$; its couplings are those of $\Sb$ on edges between these columns, and the $k$ \emph{seam edges} joining the two extreme columns carry further i.i.d.\ couplings with law $\mu$, independent of $J$.
Under (A) below, these minimizers are almost surely unique, up to a global flip when there is no end condition (Lemma~\ref{lem:strict}).

\emph{Hypotheses.}
\begin{itemize}[leftmargin=3.2em]
\item[\hA] $\mu$ has no atoms.
\item[\hH] $\mu((0,\infty))>0$, or $\Lambda$ is bipartite.
\item[\hR] $\esssup|J|/\essinf|J|>c(\Lambda):=|E(\Lambda)|+k+1$, the ratio being $\infty$ if $\essinf|J|=0$.
\item[\hG] $\mu$ has a density $g$ with $g\le g_{\max}$ on $\R$ and $g\ge g_{\min}>0$ on $[-\delta_0,\delta_0]$, for some constants $g_{\max},g_{\min},\delta_0>0$.
\end{itemize}
Hypothesis (G) implies (A) and (H) and covers the Gaussian and the uniform law on $[-1,1]$.
(A) and (H) together cover every atomless law that charges $(0,\infty)$, and every atomless law when $\Lambda$ is bipartite.
The only atomless laws covered by neither (H) nor (R) are those supported in $(-\infty,0)$, on non-bipartite $\Lambda$, with $\esssup|J|/\essinf|J|\le c(\Lambda)$.
Throughout, $c,C$ denote positive finite constants depending only on $\mu$ and $\Lambda$ (and on the choices of Section~\ref{sec:prelim}); their values may change from line to line.

\subsection{Main results}\label{sec:main}

\begin{thmx}[Unique ground-state pair]\label{thm:A}
Assume \hA, and \hH\ or \hR.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{A:i} Almost surely there is a configuration $\sigma^*=\sigma^*(J)$ with $\GS(J)=\{\sigma^*,-\sigma^*\}$.
\item\label{A:ii} The satisfaction field of $\sigma^*$ is a finitary factor of $J$: for every edge $e$ there is an almost surely finite random radius $R_e$ (a coding radius) such that, for each $r\ge0$, the event $\{R_e\le r\}$, and on it the value $\sat_e(\sigma^*)$, are determined by the couplings of the edges with both endpoints in the columns $x_e-r,\dots,x_e+1+r$, where $x_e$ is the column of the left endpoint of $e$ (of $e$ itself if $e$ is a column edge).
Under \hH, $\Pp(R_e>r)\le2(1-p_F)^{\lfloor r/b\rfloor-2}$ for all $r\ge0$, where $b=4k+3$ and $p_F\in(0,1)$ is the block probability of Section~\ref{sec:blocks}.
The same holds for $\sigma^*_y\sigma^*_z$, $y,z\in\Sb$, with the columns $x_e,x_e+1$ replaced by the columns from that of $y$ to that of $z$.
\item\label{A:iii} Let $\sigma^{(L)}$ be a ground state on $V_L$ with free ends, or the ground state on $V_L$ with an end condition $\gamma_L$ independent of $J$, or a ground state on the ring $R_{2L+1}$.
Then for every finite set $A$ of edges, $\Pp\big(\sat_e(\sigma^{(L)})=\sat_e(\sigma^*)\text{ for all }e\in A\big)\to1$ as $L\to\infty$.
\end{enumerate}
\end{thmx}

In \ref{A:iii}, a ring may be frustrated at the level of the effective chain of Section~\ref{sec:chain}; its ground state then carries exactly one exception, at the segment whose effective coupling has minimal modulus (Lemma~\ref{lem:chain}(b),(d)), and the convergence holds nonetheless.

For the next result fix $v\in\Lambda$ and let $e_0:=h_{0,v}$.
For an edge $e$ of $V_L$ let $\Ev_L(e)$ be the event that $\sat_e(\sigma^\gamma)$ is not the same for all $\gamma\in\{-1,1\}^{B_L}$, and put $\Ev_L:=\Ev_L(e_0)$.
This is the event of \cite[Thm.~7]{Ch}, adapted to the strip.

\begin{thmx}[Boundary sensitivity of order $1/L$]\label{thm:B}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{B:i} Under \hA\ and \hH, $\Pp(\Ev_L)\le C\log L/L$ for all $L\ge2$.
\item\label{B:ii} Under \hG, $c/L\le\Pp(\Ev_L)\le C/L$ for all $L\ge1$, and $\Pp(\Ev_L(e))\le C/L$ for every column edge $e$ of $C_0$.
\item\label{B:iii} If $\mu$ is atomless and symmetric, then $\Pp(\Ev_L)\ge1/(384L)$ for all $L\ge1$.
\end{enumerate}
\end{thmx}

Thus, under (G), the order $1/L$ of Chatterjee's lower bound \cite[Thm.~7]{Ch} is the true order of boundary sensitivity on strips.

For the chaos statements we use the two perturbations of \cite[p.~3]{Ch}.
Let $p\in(0,1)$ and let $J''$ be an independent copy of $J$.
Under \emph{resampling}, $J'_e:=J''_e$ for the edges $e$ in a set chosen by independent $\mathrm{Bernoulli}(p)$ coins, and $J'_e:=J_e$ otherwise.
Under the \emph{Ornstein--Uhlenbeck (OU) perturbation}, which we use only for a centred Gaussian $\mu$, $J':=(1-p)J+\sqrt{2p-p^2}\,J''$.
In both cases $J'$ has the same law as $J$.
The seam couplings of rings are perturbed in the same way.

\begin{thmx}[Chaos]\label{thm:C}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{C:i} Assume \hA\ and \hH, let $e=xy$ be an edge, and let $\sigma,\sigma'$ be ground states for $J,J'$ on $V_L$ with free ends, or on $V_L$ with end conditions independent of $(J,J')$, or on the ring $R_{2L+1}$.
Then $q(p):=\lim_{L\to\infty}\E[\sigma_x\sigma_y\sigma'_x\sigma'_y]$ exists and is the same for these three choices.
Under resampling, $1-q(p)\le Cp$ for all $p\in(0,1)$; under the OU perturbation ($\mu$ centred Gaussian), $q(p)\to1$ as $p\to0$.
In particular, for Gaussian couplings on $R_{2L+1}$ and either perturbation, $\lim_{p\to0}\lim_{L\to\infty}\E[\sigma_x\sigma_y\sigma'_x\sigma'_y]=1$: the strip analogue of the question in \cite[p.~10]{Ch} has a negative answer.
\item\label{C:ii} Let $\sigma,\sigma'$ be ground states for $J,J'$ on $V_L$ with free ends and $R:=|V_L|^{-1}\sum_{z\in V_L}\sigma_z\sigma'_z$.
Under \hG\ and resampling,
\[
(1-p)^{|E(V_L)|}\ \le\ \E R^2\ \le\ \frac{C}{Lp}+\frac{C}{L^2}\qquad(L\ge1,\ p\in(0,1)),
\]
so that, along $p=p_L$, $\E R^2\to0$ if and only if $Lp_L\to\infty$.
Under the OU perturbation with $\mu$ centred Gaussian, $\E R^2\le C/(L\sqrt p)$.
\end{enumerate}
\end{thmx}

In \ref{C:i}, $\sigma_x\sigma_y\sigma'_x\sigma'_y$ is well defined even when $\sigma,\sigma'$ are only determined up to a global flip, and so is $R^2$ in \ref{C:ii}.
The question of \cite[p.~10]{Ch} concerns the periodic box $\{-L,\dots,L\}^d$; the ring $R_{2L+1}$ is its strip analogue, and the question for $\Z^d$, $d\ge2$, is untouched.

\begin{thmx}[Central limit theorem]\label{thm:D}
Assume \hA, \hH\ and $\int x^2\,\mu(\dd x)<\infty$.
Let $\Hc_n$ be the ground-state energy of $V^{(n)}:=\{1,\dots,n\}\times\Lambda$ with free ends.
There are $e_\infty\in\R$ and $s^2\in(0,\infty)$ such that
\[
\frac{\Hc_n-e_\infty n}{\sqrt n}\ \Longrightarrow\ \mathcal N(0,s^2)\qquad(n\to\infty).
\]
The same holds, with the same $e_\infty$ and $s^2$, for the ground-state energy of $V^{(n)}$ with an end condition on $C_1\cup C_n$ independent of $J$, and for the ground-state energy of the ring $R_n$.
\end{thmx}

The last result concerns the model of Wang, Zhu and Chueng \cite[\S2]{WZC}.
Fix $k\ge1$ and consider $\{1,\dots,k\}\times\{1,\dots,n\}\subset\Z^2$ (thickness $k$, tangential length $n$; they write $L$ for $k$) with i.i.d.\ centred Gaussian couplings $J_e$ of variance $v>0$ on its nearest-neighbour edges $e$, and an independent face field $(h_j)_{1\le j\le n}$ (their $K_j$), i.i.d.\ $\mathcal N(0,v)$, acting on the sites $(1,j)$.
Let
\[
\Hc^{\mathrm{free}}_{k,n}:=\min_\sigma\Big(-\sum_e J_e\sigma_e\Big),\qquad \Hc^{\mathrm{fix}}_{k,n}:=\min_\sigma\Big(-\sum_e J_e\sigma_e-\sum_{j=1}^n h_j\sigma_{(1,j)}\Big),
\]
and $\Delta\Hc_{k,n}:=\Hc^{\mathrm{fix}}_{k,n}-\Hc^{\mathrm{free}}_{k,n}$, the zero-temperature free-to-fixed correction $\Delta E_{L,n}$ of \cite[eq.~(8)]{WZC}.
This is the strip of Theorem~\ref{thm:D} with $\Lambda$ a path of $k$ vertices, the field acting on an end vertex of the path; in particular $\Hc^{\mathrm{free}}_{k,n}$ is the energy $\Hc_n$ of Theorem~\ref{thm:D}.

\begin{thmDp}\phantomsection\label{thm:Dp}
For every $k\ge1$ there are $\delta_k\in\R$ and $s_k^2\in(0,\infty)$ such that $(\Delta\Hc_{k,n}-\delta_kn)/\sqrt n\Rightarrow\mathcal N(0,s_k^2)$ as $n\to\infty$.
\end{thmDp}

By \cite[Thm.~4.2]{WZC}, $\Delta\Hc_{k,n}/n$ converges almost surely to their zero-temperature tangential pressure (their $s_L(\infty)$ with $L=k$, \cite[eq.~(21)]{WZC}); since Theorem~D$'$ gives $\Delta\Hc_{k,n}/n\to\delta_k$ in probability, $\delta_k$ is that pressure.
Their almost-additivity bound \cite[Lemma~4.1, eq.~(18)]{WZC}, which holds at zero temperature, gives $|\E\Delta\Hc_{k,m+n}-\E\Delta\Hc_{k,m}-\E\Delta\Hc_{k,n}|\le C_k:=2k\sqrt{2v/\pi}$; Fekete's lemma applied to the subadditive sequence $\E\Delta\Hc_{k,n}+C_k$ and the superadditive sequence $\E\Delta\Hc_{k,n}-C_k$ then gives $|\E\Delta\Hc_{k,n}-\delta_kn|\le C_k$ for all $n$.
Hence Theorem~D$'$ also holds with the mean centring: the centred strip correction of \cite[\S8]{WZC} satisfies $(\Delta\Hc_{k,n}-\E\Delta\Hc_{k,n})/\sqrt n\Rightarrow\mathcal N(0,s_k^2)$.

\subsection{Relation to earlier work}\label{sec:literature}

\paragraph{The chain and the strip.}
For $k=1$, $\Sb=\Z$ and Theorem~\ref{thm:A}\ref{A:i} is the observation of Arguin and Damron that $\GS(J)$ has exactly two elements, given by $\sigma_x\sigma_y=\sgn J_{xy}$ \cite[p.~3]{AD}.
For $k\ge2$, $\Sb$ contains $4$-cycles, and a $4$-cycle with an odd number of negative couplings cannot be fully satisfied.
Theorem~\ref{thm:A} shows that this frustration does not create further ground states.
The mechanism is that forced columns cut the strip into segments, and the ground state is then decided by a one-dimensional chain of effective couplings $K_i$ (Section~\ref{sec:chain}); on this chain the argument for $\Z$ applies up to a weakest-link correction.

\paragraph{Loebl's strip construction.}
Loebl \cite[\S2, pp.~2--3]{Lo} shows that on the strip lattice $C_k$ (vertical coordinate in $\Z$, horizontal coordinate in $\{-k,\dots,k\}$, Gaussian couplings), suitable sequences of \emph{c-groundstates} of finite sub-strips have finitely incongruent limits.
A c-groundstate is a minimizer under a boundary condition that fixes the spins along the whole boundary of the finite sub-strip, including its two lateral sides, so as to satisfy as many boundary edges as possible.
The lateral sides do not recede in the limit.
The limits are therefore minimal only under flips that avoid the lateral sides, and they need not be ground states of the free or periodic strip in the sense of \eqref{eq:GS}; by Theorem~\ref{thm:A}\ref{A:i}, at most one of two finitely incongruent limits can be one.
There is no conflict with Theorem~\ref{thm:A}\ref{A:i}.

\paragraph{Boundary sensitivity.}
Chatterjee's Theorem~7 \cite[p.~9]{Ch} gives probability at least $1/(32L)$ for the analogous event in a box of side $L$ in $\Z^d$, $d\ge2$, with Gaussian couplings and a neighbour pair at the centre (our $L$ is a half-length, his a side length).
His proof \cite[\S2.7, pp.~23--25]{Ch} works on a periodic cube of side $100L$ and uses two paths from the origin to the point $4Le_1$, each staying far from one half of the boundary of a cube around the origin, both of length at most $16L$, which is possible for $d\ge2$.
On a strip the second path has to wrap around the periodic direction, so it is longer and the constant changes (Section~\ref{sec:Biii}); the argument uses only that $\mu$ is atomless and symmetric.
Theorem~\ref{thm:B}\ref{B:ii} shows that under (G) the order $1/L$ is attained, so on strips a boundary sensitivity of order exactly $1/L$ coexists with a unique ground-state pair.

\paragraph{Chaos.}
Chatterjee's Theorem~1 \cite[p.~4]{Ch} holds on general finite graphs.
On $V_L$ with free ends its hypotheses hold with $\beta=1$, and it gives $\E R^2\le C/(Lp)$ for Gaussian couplings under both perturbations.
He notes that the threshold $1/L$ ``may not be optimal'' \cite[p.~5]{Ch}.
Chen, Kim and Sen \cite{CKS} extend his method to symmetric laws.
Their Theorem~1.3 applies to $V_L$ with free ends (a ball of radius $r\ge1$ has at most $3kr$ sites), and for every symmetric atomless law, at zero temperature ($\beta=\infty$ in their notation) and under resampling (their discrete perturbation, with $p=1-e^{-t}$), it gives $\E R^2\le1/|V_L|+C/(|V_L|t)\le C/(Lp)$; their Remark~1.4(2) gives $\E R^2\ge c$ when $t\le1/|E(V_L)|$, that is, when $p\le1-e^{-1/|E(V_L)|}$.
With free ends, Theorem~\ref{thm:C}\ref{C:ii} adds the upper bound $C/(Lp)+C/L^2$ for every law satisfying (G), which need not be symmetric; the lower bound $(1-p)^{|E(V_L)|}$, which stays bounded below whenever $pL$ is bounded, so that the threshold is exactly $1/L$ under resampling; a self-contained proof by renewal; and, under the OU perturbation, the bound $C/(L\sqrt p)$, so that the site overlap is already chaotic when $pL^2\to\infty$.
For the bond overlap, Chatterjee recalls that it does not drop to zero under small perturbations, and asks whether, for neighbours $i,j$ in the periodic box $\{-L,\dots,L\}^d$, $\lim_{p\to0}\lim_{L\to\infty}|\E(\sigma_i\sigma_j\sigma'_i\sigma'_j)|<1$ \cite[p.~10]{Ch}.
Theorem~\ref{thm:C}\ref{C:i} gives the value $1$ on the ring $R_{2L+1}$.
Our forcing blocks, on which all couplings of a block lie in a short window, are of the type used by Arguin and Hanson to show absence of disorder chaos in the narrow sense for general couplings \cite[\S2.2, Prop.~2.1, p.~5]{AH}; in $\Z^d$ such blocks yield a positive density of satisfied edges, while on a strip they force a whole column (Lemma~\ref{lem:zone}).

\paragraph{The ground-state energy.}
Katzgraber, K\"orner, Liers, J\"unger and Hartmann \cite[\S III]{KKLJH} computed ground-state energies of the two-leg ladder with Gaussian couplings by a transfer-matrix algorithm; their data suggest fluctuations of the order of the square root of the length and a Gaussian limit.
Since $-\Hc_n$ is, up to a boundary term, the largest entry of a max-plus product of $n-1$ i.i.d.\ $2^k\times2^k$ transfer matrices, Theorem~\ref{thm:D} can be read as a central limit theorem for a max-plus Lyapunov exponent of i.i.d.\ transfer matrices.
Central limit theorems of that kind are known under additional hypotheses on the matrices \cite{RdVHKO}, for instance under the memory loss property, that a product of finitely many of them has rank one with positive probability \cite{Me}; our proof uses the renewal structure instead.

\paragraph{The fixed-thickness face correction.}
Wang, Zhu and Chueng \cite{WZC} prove that the expected free-to-fixed correction of a strip of fixed thickness, divided by its tangential length, converges at every finite inverse temperature and at zero temperature, and that the normalized correction itself converges almost surely and in $L^2$ \cite[Thm.~4.2, p.~5]{WZC}.
Among the next steps listed in their discussion \cite[\S8, pp.~13--14]{WZC} is a central limit theorem for the centred strip correction at fixed thickness.
Theorem~D$'$ proves it at zero temperature; the case of finite inverse temperature remains open.

\paragraph{Scope.}
The ingredients are standard: a block event that forces a column, the weakest-link argument for one-dimensional chains, and renewal--reward with Anscombe's theorem.
That quasi-one-dimensional systems have no spin-glass phase is expected in physics; the weakest-link mechanism behind Theorem~\ref{thm:B} is the heuristic of Carter, Bray and Moore \cite[p.~2]{CBM}, and Gaussian ground-state energies of the two-leg ladder are seen numerically in \cite[\S III]{KKLJH}.
Apart from the $C/(Lp)$ site-overlap bounds of \cite[Thm.~1]{Ch} and \cite[Thm.~1.3]{CKS}, we are not aware of rigorous statements of Theorems~\ref{thm:A}--D$'$ in the literature.
The constants, in particular $p_F$, are astronomically small, and we make no attempt to optimize them.

\subsection{Strategy of the proofs}\label{sec:strategy}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.31cm,y=0.8cm]
\foreach \a/\bb in {1/7,15/21,22/28,36/42} \fill[gray!22] (\a-0.45,-0.35) rectangle (\bb+0.45,2.35);
\foreach \y in {0,1,2} \draw[gray!70,line width=0.5pt] (0,\y) -- (44,\y);
\foreach \x in {0,...,44} \draw[gray!70,line width=0.5pt] (\x,0) -- (\x,2);
\foreach \x/\lab in {4/{c_{i-1}},18/{c_i},25/{c_{i+1}},39/{c_{i+2}}} {\draw[line width=1.6pt] (\x,0) -- (\x,2); \node[above] at (\x,2.35) {\footnotesize$\lab$};}
\node at (11,-0.95) {\footnotesize$K_{i-1}$};
\node at (21.5,-0.95) {\footnotesize$K_i$};
\node at (32,-0.95) {\footnotesize$K_{i+1}$};
\draw[blue!70!black,line width=1.1pt,dashed] (29.5,-0.5) -- (29.5,0.5) -- (30.5,0.5) -- (30.5,1.5) -- (29.5,1.5) -- (29.5,2.5);
\node[blue!70!black,right] at (30.6,2.55) {\footnotesize$\Wl_{i+1}$};
\end{tikzpicture}
\caption{The effective chain on a strip with $k=3$ (schematically: the blocks are drawn with $7$ columns, whereas Lemma~\ref{lem:zone} uses $b=4k+3=15$).
Shaded: blocks on which all couplings lie in a window $(a-\eta,a+\eta)$.
By Lemma~\ref{lem:zone} every ground state, in any volume containing such a block, is constant on its middle column (thick).
Between consecutive forced columns $c_i<c_{i+1}$ a ground state is, up to a global flip, one of the two configurations $\rho_i^+,\rho_i^-$, whose energies differ by $2K_i$; they differ in satisfaction exactly on a set $\Wl_i$ that meets every row (dashed, drawn in the dual).
The strip thus becomes a chain of signs with couplings $K_i$.
In infinite volume this chain has a unique ground-state pair (Theorem~\ref{thm:A}); in a box with an end condition it can carry at most one exception, at the segment of minimal $|K_i|$ (Lemma~\ref{lem:chain}).}
\label{fig:chain}
\end{figure}

The proofs rest on three ingredients.

\emph{Forcing (Section~\ref{sec:prelim}).}
Call a block of $b=4k+3$ consecutive columns an \emph{$F$-block} if all its couplings lie in $(a-\eta,a+\eta)$, where $a>0$ and $\eta<a/(4k+1)$.
Lemma~\ref{lem:zone} shows that every configuration that cannot be lowered by flips inside such a block is constant on the middle column.
Under (R) a single column with a dominant spanning tree plays the same role (Lemma~\ref{lem:tree}).
$F$-blocks occur independently with probability $p_F>0$, so the forced columns form a renewal structure, and the couplings of the segments between consecutive forced columns are i.i.d.\ up to translation (Lemma~\ref{lem:renewal}).

\emph{The effective chain (Section~\ref{sec:chain}).}
On a segment between forced columns $c_i<c_{i+1}$, a ground state is determined by the relative sign of the two columns; the two choices cost energies differing by $2K_i\ne0$ (Figure~\ref{fig:chain}).
A ground state thus induces signs $s_i$ on the forced columns, and Lemma~\ref{lem:segment} shows that reversing the signs between two segments $a<a'$ changes the energy by $2u_a+2u_{a'}$, where $u_i=K_is_is_{i+1}$.
In infinite volume this forces $s_is_{i+1}=\sgn K_i$ for all $i$, except possibly at a strict global minimum of $|K_i|$, which a translation-invariance argument rules out: this is Theorem~\ref{thm:A}.
In a box with fixed ends the same identity allows at most one \emph{exception}, located at the weakest link $\arg\min|K_i|$ (Lemma~\ref{lem:chain}).
So $\Ev_L$ requires $e_0$ to lie in the weakest segment among about $L$ segments, and a size-biasing estimate gives Theorem~\ref{thm:B}\ref{B:i} (Proposition~\ref{prop:weakest}).

\emph{Estimates and renewal (Sections~\ref{sec:B} to~\ref{sec:clt}).}
Under (G), an anti-concentration bound for $K_i$ (Lemma~\ref{lem:anticonc}) removes the logarithm.
The explicit formula $K_i=\sum_vJ_{f_v}$ for two adjacent $F$-blocks (Lemma~\ref{lem:smallball}) places the weakest link near the centre with probability bounded below, which gives the lower bound in \ref{B:ii}.
Part \ref{B:iii} is Chatterjee's argument on a ring.
Theorem~\ref{thm:C}\ref{C:i} follows from the finitary coding, and \ref{C:ii} from a renewal decomposition of the overlap over blocks that are $F$-blocks for both $J$ and $J'$.
Theorem~\ref{thm:D} is renewal--reward with Anscombe's theorem, and Theorem~D$'$ uses a variant of the forcing lemma with the face field (Lemma~\ref{lem:field}).

\subsection{Open problems}\label{sec:open}

\begin{enumerate}[label=\arabic*.]
\item The upper bound $C/L$ in Theorem~\ref{thm:B} without a density. Only $C\log L/L$ is proved under (A) and (H); the proof needs anti-concentration of $K_i$ given the segment length.
\item Theorem~\ref{thm:A} for the only atomless laws covered by neither (H) nor (R): does the strip have a unique ground-state pair when $\mu$ is supported in $(-\infty,0)$, $\Lambda$ is not bipartite and $\esssup|J|/\essinf|J|\le c(\Lambda)$?
\item The lower bound $c/L$ for column edges in Theorem~\ref{thm:B}\ref{B:ii}.
\item A converse for the OU perturbation in Theorem~\ref{thm:C}\ref{C:ii}: does $pL^2\to0$ prevent site chaos?
\item Site chaos with fixed end conditions for non-Gaussian laws. The exception at the weakest link splits the overlap; for Gaussian couplings, \cite[Thm.~1]{Ch} applies (Remark~\ref{rem:chatterjee}), while \cite[Thm.~1.3]{CKS} treats free boundaries only.
\item The central limit theorem of Theorem~D$'$ at finite inverse temperature.
\end{enumerate}

\emph{Organization.}
Section~\ref{sec:prelim} collects strictness, forcing and renewal.
Section~\ref{sec:chain} sets up the effective chain and proves Theorem~\ref{thm:A} and Theorem~\ref{thm:B}\ref{B:i}.
Section~\ref{sec:B} proves Theorem~\ref{thm:B}\ref{B:ii}--\ref{B:iii}, Section~\ref{sec:chaos} Theorem~\ref{thm:C}, and Section~\ref{sec:clt} Theorems~\ref{thm:D} and~D$'$.
Appendix~\ref{app:facts} contains three elementary facts.

\section{Strictness, forcing and renewal}\label{sec:prelim}

\subsection{Volumes and strictness}

A \emph{volume} is one of the following: the strip $\Sb$; a box $V=\{x_1,\dots,x_2\}\times\Lambda$ with boundary set $B=C_{x_1}\cup C_{x_2}$ (end condition) or $B=\emptyset$ (free ends); a ring $R_N$ with $B=\emptyset$.
For $A\subset V$ finite let $\partial_VA$ be the set of edges of $V$ with exactly one endpoint in $A$.
A configuration $\sigma$ on $V$ is \emph{locally minimal on} $U\subset V\setminus B$ if $2\sum_{e\in\partial_VA}J_e\sigma_e\ge0$ for every finite $A\subset U$, that is, if no flip of a finite subset of $U$ lowers the energy (see \eqref{eq:flip}).
A \emph{ground state in} $V$ is a configuration that is locally minimal on $V\setminus B$.
In $\Sb$ these are the elements of $\GS(J)$; in a finite volume they are the minimizers of $H_V$ given the values on $B$.

\begin{lemma}[Strictness]\label{lem:strict}
Assume \hA. Almost surely, for every finite nonempty set $F$ of coupling variables of the model (including seam couplings, perturbed couplings and, in Section~\ref{sec:clt}, face fields) and every $(c_f)\in\{\pm1,\pm2\}^F$, $\sum_{f\in F}c_fJ_f\ne0$.
Consequently, almost surely: in a box with $B\ne\emptyset$ the ground state with given boundary values is unique; in a box with free ends and in a ring the ground state is unique up to a global flip; and every $\sigma\in\GS(J)$ satisfies $\sum_{e\in\partial A}J_e\sigma_e>0$ for every finite nonempty $A$.
\end{lemma}

\begin{proof}
For fixed $F$ and $(c_f)$ pick $f_0\in F$. Conditionally on the other variables, $\sum c_fJ_f=0$ requires $J_{f_0}$ to take one value, which has probability $0$ since $\mu$ (and the Gaussian law of the face fields) is atomless.
There are countably many pairs $(F,(c_f))$.
If $\sigma\ne\sigma'$ have the same values on $B\ne\emptyset$, let $A=\{\sigma\ne\sigma'\}$; every component of $V\setminus B$ is adjacent to $B$, so $\partial_VA\ne\emptyset$, and $H_V(\sigma')-H_V(\sigma)=2\sum_{e\in\partial_VA}J_e\sigma_e\ne0$.
The case $B=\emptyset$ is the same with $\sigma'\ne\pm\sigma$, since $V$ is connected; the last claim follows from \eqref{eq:flip}.
This is the standard observation of \cite[p.~3]{Ch}.
\end{proof}

\begin{lemma}[Bipartite gauge]\label{lem:gauge}
Let $\Lambda$ be bipartite with a proper colouring $\chi:\Lambda\to\{-1,1\}$, and put $\epsilon(x,v):=(-1)^x\chi(v)$ on $\Sb$.
Then $\tilde J_e:=J_e\epsilon_x\epsilon_y=-J_e$ for every edge $e=xy$ of $\Sb$, and $\sigma\mapsto\sigma\epsilon$ maps ground states for $J$ in any box (with $\gamma\mapsto\gamma\epsilon$ on $B$) to ground states for $\tilde J$, preserving energies, the satisfaction of every edge, and products $\sigma_z\sigma'_z$ of two configurations.
\end{lemma}

\begin{proof}
Every edge of $\Sb$ joins sites of opposite $\epsilon$, and $\tilde J_e(\sigma\epsilon)_e=J_e\sigma_e$.
\end{proof}

All statements in Theorems~\ref{thm:A}--\ref{thm:D} transfer under this transformation: it preserves energies and satisfactions, $\gamma\mapsto\gamma\epsilon$ is a bijection of end conditions (so $\Ev_L$ is preserved), resampling commutes with it, and products $\sigma^*_y\sigma^*_z$ change only by the deterministic sign $\epsilon_y\epsilon_z$.
If (H) holds because $\Lambda$ is bipartite and $\mu((0,\infty))=0$, then by (A) the law of $\tilde J=-J$ charges $(0,\infty)$.
On a ring $R_N$, with its columns identified with $\{-\lfloor N/2\rfloor,\dots,\lceil N/2\rceil-1\}$, $\epsilon$ is defined on all sites; for $N$ odd the two extreme columns have the same parity, so $\epsilon_x\epsilon_y=+1$ on the seam edges and $\tilde J=J$ there, and the seam couplings keep law $\mu$.
Seam edges enter the arguments below only through the segment that crosses the seam, where we use nothing about their law beyond (A).
\emph{Hence, when proving statements under \hA\ and \hH, we assume $\mu((0,\infty))>0$ without loss of generality.}

\subsection{Forcing patterns}

Let $\mathcal B^{(b)}:=\{0,\dots,b-1\}\times\Lambda$ and $E(\mathcal B^{(b)})$ the set of edges with both endpoints in $\mathcal B^{(b)}$.
For $x\in\Z$, $\mathcal B_x^{(b)}:=\mathcal B^{(b)}+x$ denotes the translate by $x$ columns.

\begin{definition}[Forcing pattern]\label{def:pattern}
A \emph{forcing pattern} is a triple $(b,F,\tau)$ with $b\ge3$ odd, $\tau\in\{-1,1\}^\Lambda$, and $F=\prod_{e\in E(\mathcal B^{(b)})}A_e$ a product of Borel sets with $p_F:=\prod_e\mu(A_e)>0$, such that the following holds.
Let $V$ be a volume, and let $x$ be such that $\mathcal B^{(b)}_x\subset V$, the couplings on $E(\mathcal B^{(b)}_x)$ (translated) lie in $F$, and the open interior $\{x+1,\dots,x+b-2\}\times\Lambda$ avoids $B$ (for a ring, $\mathcal B_x^{(b)}$ contains no seam edge).
Then every configuration on $V$ that is locally minimal on the open interior equals $\tau$ or $-\tau$ on the middle column $C_{x+\ell}$, $\ell:=(b-1)/2$.
\end{definition}

The next pattern uses blocks of the type of Arguin and Hanson \cite[\S2.2, Prop.~2.1]{AH}, on which all couplings lie in a short interval.

\begin{lemma}[Zone forcing]\label{lem:zone}
Let $a>0$, $0<\eta<a/(4k+1)$, $W:=(a-\eta,a+\eta)$, $\ell\ge2k+1$, $b=2\ell+1$, and $F:=W^{E(\mathcal B^{(b)})}$.
If $\mu(W)>0$, then $(b,F,+)$ is a forcing pattern, where $+$ denotes the all-plus configuration on $\Lambda$.
\end{lemma}

\begin{proof}
Let $x_0$ be the middle column of a block with all couplings in $W$, let $Z=[x_0-\ell,x_0+\ell]$ be its columns and $I=(x_0-\ell,x_0+\ell)$ its open interior, and let $\sigma$ be locally minimal on $I\times\Lambda$.
All couplings inside the block are positive, so an edge inside the block is satisfied if and only if its endpoints agree.
Call a column \emph{mixed} if $\sigma$ is not constant on it; since $\Lambda$ is connected, a mixed column in $Z$ contains an unsatisfied column edge.
Suppose that $C_{x_0}$ is mixed.

\emph{Step 1: some column in $[x_0-\ell,x_0-1]$, and some column in $[x_0+1,x_0+\ell]$, is constant.}
Otherwise, say on the left, the $\ell$ columns $x_0-\ell+1,\dots,x_0$ are mixed and lie in $I$.
Let $\sigma'$ equal $+$ on $I\times\Lambda$ and $\sigma$ elsewhere.
At least $\ell$ unsatisfied edges inside $I\times\Lambda$ (one column edge per mixed column) become satisfied, each lowering the energy by at least $2(a-\eta)$; satisfied edges inside $I\times\Lambda$ stay satisfied; and the only other edges touching $I\times\Lambda$ are the $2k$ horizontal edges to $C_{x_0\pm\ell}$, each raising the energy by at most $2(a+\eta)$.
Hence
\[
H(\sigma')-H(\sigma)\le-2\ell(a-\eta)+4k(a+\eta)\le-2(2k+1)(a-\eta)+4k(a+\eta)=-2a+(8k+2)\eta<0,
\]
contradicting local minimality. Let $y_L<x_0<y_R$ be the constant columns nearest to $x_0$; all columns strictly between them are mixed and lie in $I$.

\emph{Step 2: $\sigma$ takes opposite values on $C_{y_L}$ and $C_{y_R}$.}
If $\sigma\equiv s$ on both, let $Q$ be the set of sites with value $-s$ in the columns strictly between $y_L$ and $y_R$; $Q\ne\emptyset$ since $C_{x_0}$ is mixed.
All neighbours of these columns lie in $[y_L,y_R]\subset Z$, so every edge of $\partial Q$ joins $-s$ to $s$ across a positive coupling and is unsatisfied.
Flipping $Q$ changes the energy by $-2\sum_{e\in\partial Q}|J_e|<0$, a contradiction.

\emph{Step 3: conclusion.}
By a global flip assume $\sigma\equiv+$ on $C_{y_L}$ and $\sigma\equiv-$ on $C_{y_R}$.
Among the edges touching the columns strictly between $y_L$ and $y_R$, $\sigma$ has at least $k+1$ unsatisfied ones: in each row a horizontal edge where the sign changes from $+$ to $-$, and a column edge of $C_{x_0}$.
Let $\sigma'$ equal $+$ on the columns in $(y_L,x_0]$, $-$ on the columns in $(x_0,y_R)$, and $\sigma$ elsewhere.
Among the edges touching the modified columns, $\sigma'$ leaves exactly the $k$ edges $h_{x_0,u}$, $u\in\Lambda$, unsatisfied.
Let $t\le k$ be the number of edges unsatisfied by $\sigma'$ but not by $\sigma$; then at least $(k+1)-(k-t)=t+1$ edges are unsatisfied by $\sigma$ but not by $\sigma'$, and
\[
H(\sigma')-H(\sigma)\le2t(a+\eta)-2(t+1)(a-\eta)=-2a+(4t+2)\eta\le-2a+(4k+2)\eta<0,
\]
a contradiction. Hence $C_{x_0}$ is constant.
All flips used are of subsets of $I\times\Lambda$, and all edges involved lie in the block, so the argument is the same in every volume.
\end{proof}

\begin{lemma}[Tree forcing]\label{lem:tree}
Let $T$ be a spanning tree of $\Lambda$, $s\in\{-1,1\}$, $M,\varepsilon'>0$ with $M\ge c(\Lambda)\varepsilon'$, and let $\tau\in\{-1,1\}^\Lambda$ satisfy $\tau_u\tau_v=s$ for $uv\in T$.
Let $F=\prod_{e\in E(\mathcal B^{(3)})}A_e$ with $A_e=s\cdot(M,\infty)$ for the edges of $T$ in the middle column $C_1$, $A_e=(-\varepsilon',\varepsilon')$ for the other column edges of $C_1$ and the $2k$ horizontal edges incident to $C_1$, and $A_e=\R$ for all other edges.
If $p_F>0$, then $(3,F,\tau)$ is a forcing pattern.
Under \hR\ one can choose $M,\varepsilon',s$ with $p_F>0$.
\end{lemma}

\begin{proof}
Let $\sigma$ be locally minimal on the middle column, and suppose a tree edge $e$ of the middle column is unsatisfied.
Let $A$ be one of the two components of $T\setminus e$, as a set of sites of the middle column; then $|A|\le k-1$, and the only tree edge in $\partial A$ is $e$.
Flipping $A$ satisfies $e$, gaining more than $2M$, and changes each of the at most $|E(\Lambda)|-(k-1)$ non-tree column edges and the $2|A|$ horizontal edges at $A$ by at most $2\varepsilon'$.
The energy change is at most $-2M+2\varepsilon'(|E(\Lambda)|-k+1+2(k-1))=-2M+2\varepsilon'(c(\Lambda)-2)\le-4\varepsilon'<0$, a contradiction.
So all tree edges are satisfied, and $\sigma$ equals $\pm\tau$ on the middle column; the sign $s$ of the tree couplings is fixed by $F$, so $\tau$ is deterministic.
Under (R), choose $M<\esssup|J|$ and $\varepsilon'>\essinf|J|$ with $M\ge c(\Lambda)\varepsilon'$ (if $\essinf|J|=0$ take $\varepsilon'=M/c(\Lambda)$); then $\mu(|J|>M)>0$ and $\mu((-\varepsilon',\varepsilon'))>0$, and we choose $s$ with $\mu(s\cdot(M,\infty))>0$.
\end{proof}

Fixing one sign class $s$ for the tree couplings, and using blocks of width $3$ so that the patterns of different blocks involve disjoint edges, makes $\tau$ deterministic and the block events independent; this is what the renewal lemma below needs.

\emph{Convention.} From now on we fix a forcing pattern $(b,F,\tau)$ and write $\ell=(b-1)/2$.
When (A) and (H) hold (with $\mu((0,\infty))>0$ by Lemma~\ref{lem:gauge}), it is the pattern of Lemma~\ref{lem:zone} with $\ell=2k+1$, $b=4k+3$, $\tau=+$, some $a\in\operatorname{supp}\mu\cap(0,\infty)$ and some $\eta\in(0,a/(4k+1))$ so small that $\mu(W)<1$, which is possible because $\mu((a-\eta,a+\eta))\to\mu(\{a\})=0$ as $\eta\to0$ by (A); since $a\in\operatorname{supp}\mu$, then $0<\mu(W)<1$, and $p_F=\mu(W)^{|E(\mathcal B^{(b)})|}\in(0,1)$.
Under (G) we additionally take $a\le\delta_0$, which is possible since $(0,\delta_0]\subset\operatorname{supp}\mu$.
When (A) and (R) hold but (H) does not, it is the pattern of Lemma~\ref{lem:tree}.

\subsection{Blocks, segments and renewal}\label{sec:blocks}

For $m\in\Z$ let $\mathcal B_m:=\{mb,\dots,mb+b-1\}\times\Lambda$, let $F_m$ be the event that the couplings on $E(\mathcal B_m)$ lie in the translate of $F$, and let $c(m):=mb+\ell$ be its middle column.
The events $F_m$ involve disjoint sets of edges, so they are independent with probability $p_F$.
Blocks with $F_m$ are called \emph{$F$-blocks}, and $\Phi:=\{c(m):F_m\text{ occurs}\}$ is the set of \emph{forced columns}.
By Definition~\ref{def:pattern}, every $\sigma\in\GS(J)$ equals $\pm\tau$ on each column of $\Phi$.
Enumerate $\Phi=\{c_i:i\in\Z\}$ increasingly with $c_0<0<c_1$ (note $0\notin\Phi$ since $c(m)\equiv\ell\pmod b$ and $1\le\ell<b$).

The $i$-th \emph{segment} has sites $S_i:=\{c_i+1,\dots,c_{i+1}-1\}\times\Lambda$, edges $E_i$ := the edges with at least one endpoint in $S_i$, and extended edge set $E_i^+:=E_i\cup E(C_{c_{i+1}})$, where $E(C_c)$ denotes the column edges of $C_c$.
Every edge of $\Sb$ lies in exactly one $E_i^+$.
Let $G_i$ be the number of non-$F$-blocks between the blocks of $c_i$ and $c_{i+1}$, and $d_i:=c_{i+1}-c_i=b(G_i+1)$.
The \emph{segment data} $\Xi_i$ consist of $G_i$ and the couplings on $E_i^+$, translated by $-c_i$ columns.

\begin{lemma}[Renewal]\label{lem:renewal}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Almost surely $\Phi$ is unbounded in both directions.
\item For $x\in\Z$ let $\iota(x)$ be the index with $c_{\iota(x)}\le x<c_{\iota(x)+1}$. The data $(\Xi_{\iota(x)+j})_{j\ne0}$ are i.i.d.\ with a law $\nu$ not depending on $x$, and independent of $\Xi_{\iota(x)}$. Under $\nu$, $\nu(G=g)=p_F(1-p_F)^g$ for $g\ge0$.
\item The law of $\Xi_{\iota(x)}$ has density $p_F(G+1)$ with respect to $\nu$. In particular, conditionally on $G_{\iota(x)}=g$, the data $\Xi_{\iota(x)}$ have law $\nu(\cdot\mid G=g)$.
\item For $x_0\in\Z$, the segments between consecutive forced columns whose blocks lie in $[x_0,\infty)$ have i.i.d.\ data with law $\nu$, and the distance from $x_0$ to the first such forced column has an exponential tail.
\item Conditionally on the block types $\Tc:=\sigma(\1_{F_m}:m\in\Z)$, the data of distinct segments are independent, and the conditional law of the data of segment $i$ depends only on $G_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The indicators $\1_{F_m}$ are i.i.d.\ Bernoulli$(p_F)$, which gives (a).
Conditionally on $\Tc$, the vectors of couplings on $E(\mathcal B_m)$, $m\in\Z$, and the couplings of the horizontal edges between consecutive blocks are independent, with laws $\mu^{\otimes}(\cdot\mid F)$ (translated) on $F$-blocks, $\mu^{\otimes}(\cdot\mid F^c)$ on the other blocks, and $\mu$ on the edges between blocks.
Since $F$ is a product, under $\mu^{\otimes}(\cdot\mid F)$ the coordinates are independent with laws $\mu(\cdot\mid A_e)$.
The set $E_i^+$ consists of the edges of the block of $c_i$ with an endpoint to the right of $c_i$, all edges of the $G_i$ intermediate blocks, the edges between consecutive blocks from the block of $c_i$ to that of $c_{i+1}$, and the edges of the block of $c_{i+1}$ with an endpoint to the left of $c_{i+1}$ together with $E(C_{c_{i+1}})$.
Distinct segments use disjoint sets of these conditionally independent pieces, which gives (e).

For (b) and (c), let $t:=(x-\ell)/b$. For $g\ge0$ and $m\in\Z$ let $\Omega_{m,g}:=F_m\cap F^c_{m+1}\cap\dots\cap F^c_{m+g}\cap F_{m+g+1}$.
On $\Omega_{m,g}$, the forced columns $c(m)$ and $c(m+g+1)$ are consecutive, and they are $c_{\iota(x)}$ and $c_{\iota(x)+1}$ if and only if $c(m)\le x<c(m+g+1)$, that is, $m\le t<m+g+1$.
Hence the events $\Omega_{m,g}$, over $g\ge0$ and the integers $m\in(t-g-1,t]$, partition the probability space up to a null set, and for each $g$ there are exactly $g+1$ such $m$ (a half-open interval of length $g+1$ contains $g+1$ integers).
Given $\Omega_{m,g}$, the block types to the left of $m$ and to the right of $m+g+1$ are i.i.d.\ Bernoulli$(p_F)$ and independent of the couplings in the blocks $m,\dots,m+g+1$.
Hence the gaps $G_{\iota(x)+j}$, $j\ne0$, are i.i.d.\ geometric, and by (e) the data $(\Xi_{\iota(x)+j})_{j\ne0}$ are i.i.d.\ with a law $\nu$ under which $G$ is geometric and, given $G=g$, the couplings have the conditional law described above; they are independent of $\Xi_{\iota(x)}$, whose conditional law given $\Omega_{m,g}$ is $\nu(\cdot\mid G=g)$.
Therefore, for a measurable set $\mathcal A$ of segment data,
\[
\Pp(\Xi_{\iota(x)}\in\mathcal A,\ G_{\iota(x)}=g)=(g+1)\,p_F^2(1-p_F)^g\,\nu(\mathcal A\mid G=g)=p_F(g+1)\,\nu(\mathcal A\cap\{G=g\}).
\]
Part (d) follows in the same way from the fact that the first index $m$ with $mb\ge x_0$ and $F_m$ is a stopping index for the i.i.d.\ sequence of block types.
\end{proof}

The segments are thus identically distributed only after translation ($\Xi_i$ records the couplings relative to $c_i$), and the segment covering a fixed column is size-biased.
By (b), $\E[(G_{\iota(x)}+1)^q]=\int p_F(G+1)^{q+1}\,\dd\nu<\infty$ for every $q\ge0$.

\section{The effective chain; proof of Theorem A}\label{sec:chain}

\subsection{Segment energies}\label{sec:segen}

For columns $c<c'$ with $c'-c\ge2$, let $S(c,c'):=\{c+1,\dots,c'-1\}\times\Lambda$, let $E(c,c')$ be the set of edges with an endpoint in $S(c,c')$, and $H_{c,c'}(\zeta):=-\sum_{e\in E(c,c')}J_e\zeta_e$ for $\zeta\in\{-1,1\}^{[c,c']\times\Lambda}$.
For $s\in\{-1,1\}$ let
\[
\Hc^s(c,c'):=\min\{H_{c,c'}(\zeta):\ \zeta|_{C_c}=\tau,\ \zeta|_{C_{c'}}=s\tau\},
\]
let $\rho^s(c,c')$ be the minimizer (unique by Lemma~\ref{lem:strict}, since $S(c,c')$ is connected and adjacent to both end columns), and put
\[
K(c,c'):=\tfrac12\big(\Hc^-(c,c')-\Hc^+(c,c')\big),\qquad \Wl(c,c'):=\{e\in E(c,c'):\ \sat_e(\rho^+(c,c'))\ne\sat_e(\rho^-(c,c'))\}.
\]
For the segments of Section~\ref{sec:blocks} we write $\Hc_i^\pm$, $\rho_i^\pm$, $K_i$, $\Wl_i$ for these quantities with $(c,c')=(c_i,c_{i+1})$; they are functions of $\Xi_i$.
A set $\Phi'$ of columns is \emph{forced for} $\sigma$ if $\sigma|_{C_c}\in\{\tau,-\tau\}$ for every $c\in\Phi'$.

\begin{lemma}[Segments]\label{lem:segment}
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{seg:a} $\Wl(c,c')$ contains a horizontal edge of every row, and $K(c,c')=\sum_{e\in\Wl(c,c')}\vartheta_eJ_e$ with $\vartheta_e\in\{-1,1\}$. Hence a.s.\ $K(c,c')\ne0$, and $|K(c,c')|\ne|K(d,d')|$ whenever $E(c,c')\cap E(d,d')=\emptyset$.
\item\label{seg:b} Let $\sigma$ be a configuration on a volume $V\supset[c,c']\times\Lambda$ with $S(c,c')\cap B=\emptyset$, locally minimal on $S(c,c')$, with $\sigma|_{C_c}=s\tau$ and $\sigma|_{C_{c'}}=s'\tau$. Then $\sigma=s\rho^{ss'}(c,c')$ on $[c,c']\times\Lambda$, and $H_{c,c'}(\sigma)=\Hc^{ss'}(c,c')$.
\item\label{seg:c} \textup{(Reorientation.)} Let $\sigma$ be a ground state in a volume $V$, and let $\Phi'=\{c'_1<\dots<c'_M\}$ be forced for $\sigma$, with gaps at least $2$ and all columns from $c'_1$ to $c'_M$ inside $V\setminus B$. Write $\sigma|_{C_{c'_j}}=s_j\tau$, $K'_j:=K(c'_j,c'_{j+1})$ and $u_j:=K'_js_js_{j+1}$. For $1\le a<a'\le M-1$, let $\sigma^{[a,a']}$ equal $-\sigma$ on the columns $c'_{a+1},\dots,c'_{a'}$ and everything between them, $\sigma$ on the columns $\le c'_a$ and $\ge c'_{a'+1}$, and on $S(c'_a,c'_{a+1})$ and $S(c'_{a'},c'_{a'+1})$ the minimizers for the new end values. Then
\[
H_V(\sigma^{[a,a']})-H_V(\sigma)=2u_a+2u_{a'}.
\]
If $V$ is a box with free ends and $1\le a\le M-1$, the configuration $\sigma^{[a,\to]}$ that equals $-\sigma$ on all columns $\ge c'_{a+1}$, $\sigma$ on the columns $\le c'_a$, and the minimizer on $S(c'_a,c'_{a+1})$, satisfies $H_V(\sigma^{[a,\to]})-H_V(\sigma)=2u_a$.
On a ring the same holds with indices modulo $M$, the columns between $c'_{a+1}$ and $c'_{a'}$ being those of the arc that avoids $S(c'_a,c'_{a+1})$ and $S(c'_{a'},c'_{a'+1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The product $\rho^+\rho^-$ equals $\tau^2=+$ on $C_c$ and $-$ on $C_{c'}$. Along each row it changes sign at some horizontal edge $e$, where $\rho^+_e\ne\rho^-_e$; since $J_e\ne0$, $e\in\Wl(c,c')$, and $e\in E(c,c')$ because $c'-c\ge2$.
Next, $2K=\Hc^--\Hc^+=\sum_{e\in E(c,c')}J_e(\rho^+_e-\rho^-_e)$ with $\rho^+_e-\rho^-_e\in\{0,\pm2\}$, nonzero exactly on $\Wl$.
The remaining claims follow from Lemma~\ref{lem:strict}.

(b) The configuration $s\sigma$ equals $\tau$ on $C_c$ and $ss'\tau$ on $C_{c'}$. Any change of $\sigma$ inside $S(c,c')$ is a finite flip that changes only edges of $E(c,c')$, so $s\sigma|_{[c,c']\times\Lambda}$ minimizes $H_{c,c'}$ given these end values; by uniqueness it equals $\rho^{ss'}(c,c')$. The energy identity follows since $H_{c,c'}$ is invariant under a global flip.

(c) The modification is a flip of a finite subset of $V\setminus B$. Edges with both endpoints in the columns $c'_{a+1},\dots,c'_{a'}$ (or the arc between them) do not change, since $\sigma$ is flipped globally there. Every other edge touching the modified region lies in $E(c'_a,c'_{a+1})$ or $E(c'_{a'},c'_{a'+1})$.
By (b), the energy on $E(c'_a,c'_{a+1})$ passes from $\Hc^{s_as_{a+1}}$ to $\Hc^{-s_as_{a+1}}$, a change of $2K'_as_as_{a+1}=2u_a$ (note $\Hc^{-s}-\Hc^{s}=2sK$), and similarly on $E(c'_{a'},c'_{a'+1})$. For $\sigma^{[a,\to]}$, the region to the right of $c'_{a+1}$ meets no boundary and is flipped globally, so only $E(c'_a,c'_{a+1})$ changes.
\end{proof}

\subsection{Infinite volume: proof of Theorem A(i)--(ii)}

\begin{proof}[Proof of Theorem~\ref{thm:A}\textup{\ref{A:i}}]
Let $\sigma\in\GS(J)$, write $\sigma|_{C_{c_i}}=s_i\tau$ and $u_i:=K_is_is_{i+1}$.
For $a<a'$, Lemma~\ref{lem:segment}\ref{seg:c} applied in $\Sb$ to $\{c_a,\dots,c_{a'+1}\}$ gives $2u_a+2u_{a'}=H(\sigma^{[a,a']})-H(\sigma)\ge0$, and by Lemma~\ref{lem:segment}\ref{seg:a} (the edge sets $E_a,E_{a'}$ are disjoint) $u_a+u_{a'}\ne0$, so $u_a+u_{a'}>0$.
Hence at most one $u_a$ is negative, and if $u_a<0$ then $|K_{a'}|\ge u_{a'}>-u_a=|K_a|$ for all $a'\ne a$: segment $a$ is a strict global minimizer of $|K_i|$.

This weakest-link alternative is ruled out by translation invariance.
Let $X^*(J):=c_a$ if some $a$ satisfies $|K_a|<|K_i|$ for all $i\ne a$, and $X^*(J):=\infty$ otherwise; $X^*$ depends on $J$ only.
Let $\theta$ shift the couplings by one block, $(\theta J)_e:=J_{e+b}$ where $e+b$ is $e$ translated by $b$ columns.
Then $F_m(\theta J)=F_{m+1}(J)$, the forced columns and segments of $\theta J$ are those of $J$ translated by $-b$, and $X^*(\theta J)=X^*(J)-b$.
Since $\theta$ preserves the law of $J$, $\Pp(X^*=x)=\Pp(X^*(\theta^mJ)=x)=\Pp(X^*=x+mb)$ for all $m\in\Z$; summing over $m$ shows $\Pp(X^*=x)=0$ for every $x$, so $\Pp(X^*<\infty)=0$.

Therefore, almost surely, every $\sigma\in\GS(J)$ satisfies $s_is_{i+1}=\sgn K_i$ for all $i$. The signs $s_i$ are then determined up to a global sign, and by Lemma~\ref{lem:segment}\ref{seg:b} so is $\sigma$ on every segment; every site lies in a forced column or a segment.
Thus $\GS(J)\subset\{\sigma^*,-\sigma^*\}$, where $\sigma^*$ has $s_0=+$, $s_{i+1}=s_i\sgn K_i$ and $\sigma^*=s_i\rho_i^{\sgn K_i}$ on $[c_i,c_{i+1}]\times\Lambda$.
Finally $\GS(J)\ne\emptyset$: a subsequential limit of free-end ground states on $V_L$, in the product topology, satisfies each inequality in \eqref{eq:GS}, since each involves finitely many spins and holds for $V_L\supset A\cup\partial A$.
As $\GS(J)$ is closed under the global flip, $\GS(J)=\{\sigma^*,-\sigma^*\}$.
Under (R) the same proof applies with the pattern of Lemma~\ref{lem:tree}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}\textup{\ref{A:ii}}]
Let $e$ be an edge and $x_e$ the column of its left endpoint (the column of $e$ if it is a column edge).
If $e\in E(C_c)$ with $c\in\Phi$, then $\sat_e(\sigma^*)=\sat_e(\tau)$ is determined by $J_e$ and the block of $c$.
Otherwise $e\in E_i$ for the segment $i=\iota(x_e)$, and by the proof of \ref{A:i}, $\sigma^*=\pm\rho_i^{\sgn K_i}$ on $[c_i,c_{i+1}]\times\Lambda$, so $\sat_e(\sigma^*)=\sat_e(\rho_i^{\sgn K_i})$ is a function of the couplings on $E_i$.
Let $R_e$ be the least $r$ such that an $F$-block lies in the columns $[x_e-r,x_e]$ and another in $[x_e+1,x_e+1+r]$.
On $\{R_e\le r\}$, the forced columns $c_i\le x_e<c_{i+1}$ nearest to $x_e$, their blocks, the absence of $F$-blocks between them, and the couplings on $E_i$ are all determined by the couplings of the edges joining columns in $[x_e-r,x_e+1+r]$ (note $r\ge b-1\ge\ell$ on this event), and so is $\{R_e\le r\}$.
An interval of $r+1$ consecutive columns contains at least $\lfloor (r+1)/b\rfloor-1$ blocks of the grid, so
\[
\Pp(R_e>r)\le2(1-p_F)^{\lfloor (r+1)/b\rfloor-1}\le2(1-p_F)^{\lfloor r/b\rfloor-2};
\]
under (H) the pattern is that of Lemma~\ref{lem:zone} with $b=4k+3$.
For $y,z\in\Sb$, $\sigma^*_y\sigma^*_z$ is the product of $\sgn(J_f)(2\sat_f(\sigma^*)-1)$ over the edges $f$ of a path from $y$ to $z$ inside the columns between those of $y$ and $z$; the same window argument applies with $[x_e,x_e+1]$ replaced by that range of columns.
\end{proof}

\begin{remark}
The map $J\mapsto(\sat_e(\sigma^*(J)))_e$ commutes with translations of $\Z$: by uniqueness, $\sigma^*$ of the translated couplings is the translate of $\pm\sigma^*$. With \ref{A:ii}, this makes the satisfaction field a finitary factor of the i.i.d.\ field $J$.
\end{remark}

\subsection{The finite-volume chain}

For a box $V=\{x_1,\dots,x_2\}\times\Lambda$, let $\Phi_V$ be the set of forced columns whose block lies in $[x_1,x_2]$, and let $I(V)$ be the set of indices $i$ with $c_i,c_{i+1}\in\Phi_V$; these are the \emph{complete} segments of $V$.
For the ring $R_N$ we use $\Phi_V$ and $I(V)$ of the box formed by its columns; its forced columns $c'_1<\dots<c'_M$ are then joined cyclically, the last segment from $c'_M$ to $c'_1$ crossing the seam, with $K'_M$ defined on the ring as in Section~\ref{sec:segen}.
By Definition~\ref{def:pattern}, $\Phi_V$ is forced for every ground state in $V$.

\begin{lemma}[Finite-volume chain]\label{lem:chain}
Let $V$ be a box with an end condition, a box with free ends, or a ring, and let $\Phi'=\{c'_1<\dots<c'_M\}$ be forced for a ground state $\sigma$ in $V$ and satisfy the hypotheses of Lemma~\ref{lem:segment}\ref{seg:c} (for a ring, $M\ge2$). Call segment $j$ an \emph{exception} if $s_js_{j+1}\ne\sgn K'_j$ (indices modulo $M$ on the ring). Then almost surely:
\begin{enumerate}[label=\textup{(\alph*)}]
\item there is at most one exception;
\item if segment $j$ is an exception, then $|K'_j|<|K'_i|$ for every other segment $i$;
\item with free ends there is no exception;
\item on a ring there is an exception if and only if $\prod_{j=1}^M\sgn K'_j=-1$, and then there is exactly one;
\item on a non-exceptional segment $j$, $\sat_e(\sigma)=\sat_e(\rho^{\sgn K'_j}(c'_j,c'_{j+1}))$ for $e\in E(c'_j,c'_{j+1})$; on the exceptional segment the two satisfactions differ exactly on $\Wl(c'_j,c'_{j+1})$.
\end{enumerate}
In particular, if $e\in E_\iota$ with $\iota\in I(V_L)$, then $\Ev_L(e)\subset\{|K_\iota|<|K_i|\ \forall i\in I(V_L)\setminus\{\iota\}\}\cap\{e\in\Wl_\iota\}$.
\end{lemma}

\begin{proof}
(a) If $j<j'$ were exceptions, then $u_j=-|K'_j|$, $u_{j'}=-|K'_{j'}|$, and Lemma~\ref{lem:segment}\ref{seg:c} would give a flip of $V\setminus B$ with energy change $-2|K'_j|-2|K'_{j'}|<0$.
(b) If $j$ is an exception and $i\ne j$ is not, reorienting between them changes the energy by $2u_j+2u_i=-2|K'_j|+2|K'_i|$, which must be $\ge0$; strictness follows from Lemma~\ref{lem:segment}\ref{seg:a}.
(c) With free ends, $\sigma^{[j,\to]}$ changes the energy by $2u_j=-2|K'_j|<0$ if $j$ is an exception.
(d) Around the ring $\prod_j s_js_{j+1}=1$, and $s_js_{j+1}=\sgn K'_j\cdot(-1)^{\1\{j\text{ exception}\}}$, so the number of exceptions is odd exactly when $\prod_j\sgn K'_j=-1$; combine with (a).
(e) follows from Lemma~\ref{lem:segment}\ref{seg:b}: on segment $j$, $\sigma=\pm\rho^{s_js_{j+1}}$, and $\rho^+,\rho^-$ differ in satisfaction exactly on $\Wl$.
For the last claim, apply (e) with $\Phi'=\Phi_{V_L}$: if segment $\iota$ is not an exception for $\sigma^\gamma$, or $e\notin\Wl_\iota$, then $\sat_{e}(\sigma^\gamma)=\sat_{e}(\rho_\iota^{\sgn K_\iota})$ does not depend on $\gamma$; and by (b) an exception at $\iota$ requires $|K_\iota|<|K_i|$ for all $i\in I(V_L)\setminus\{\iota\}$.
\end{proof}

\subsection{The weakest-link estimate; proof of Theorems A(iii) and B(i)}

By Lemma~\ref{lem:chain}, an exception at the segment of a given edge requires that segment to be the weakest link among the complete segments of the box.
The heuristic behind the following estimate is that of Carter, Bray and Moore \cite[p.~2]{CBM}: in a strip of aspect ratio $R$ an interface can sit at order $R$ independent places, its energy is the smallest of the corresponding energies, and it enters a given region near the boundary with probability of order $1/R$.
Let $\mathsf F(t):=\nu(|K|\le t)$, where $K$ is the effective coupling of a segment with data distributed as $\nu$.

\begin{proposition}[Weakest link]\label{prop:weakest}
Assume \hA\ and fix a forcing pattern as in the Convention. Let $e$ be an edge that is not a column edge of a forced column, let $x_e$ be the column of its left endpoint, and $\iota:=\iota(x_e)$.
Let $V=\{x_1,\dots,x_2\}\times\Lambda$ be a box with $x_e-x_1\ge L$ and $x_2-x_e\ge L$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pp(\iota\notin I(V))\le2(1-p_F)^{\lfloor L/b\rfloor-1}$;
\item there are $c,\bar c,C>0$ such that, with $n_L:=\lceil\bar cL\rceil$, for all $L\ge2$,
\[
\Pp\big(\iota\in I(V),\ |K_\iota|<|K_i|\ \forall i\in I(V)\setminus\{\iota\}\big)\ \le\ e^{-cL}+\E\big[(1-\mathsf F(|K_\iota|))^{n_L}\big]\ \le\ C\,\frac{\log L}{L}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppose an $F$-block $\mathcal B_m$ lies in the columns $[x_1,x_e]$ and another, $\mathcal B_{m'}$, in $[x_e+1,x_2]$. Then $c(m)\le c_\iota\le x_e<c_{\iota+1}\le c(m')$, so the blocks of $c_\iota$ and $c_{\iota+1}$ lie in the columns $[mb,m'b+b-1]\subset[x_1,x_2]$. Each of the two intervals contains at least $\lfloor L/b\rfloor-1$ blocks of the grid, so the probability that one of them contains no $F$-block is at most $2(1-p_F)^{\lfloor L/b\rfloor-1}$.

(b) Let $\bar c:=p_F/(8b)$ and $n:=n_L$. If $c_{\iota+n+1}+\ell\le x_e+L$, then on $\{\iota\in I(V)\}$ the segments $\iota+1,\dots,\iota+n$ are complete. Since $c_{\iota+1}-x_e\le d_\iota$,
\[
\Pp(c_{\iota+n+1}+\ell>x_e+L)\le\Pp(d_\iota>L/2)+\Pp\Big(\sum_{j=1}^nd_{\iota+j}>L/2-\ell\Big).
\]
By Lemma~\ref{lem:renewal}(c), $\Pp(d_\iota>L/2)\le\sum_{g:\,b(g+1)>L/2}p_F^2(g+1)(1-p_F)^g\le e^{-cL}$ for large $L$.
The variables $d_{\iota+j}/b=G_{\iota+j}+1$, $j\ge1$, are i.i.d.\ geometric with mean $1/p_F$ and exponential moments, so by a Chernoff bound $\Pp(\sum_{j\le n}(G_{\iota+j}+1)\ge2n/p_F)\le e^{-cn}$, and $2nb/p_F\le L/4+2b/p_F\le L/2-\ell$ for large $L$.
Hence the first probability in (b) is at most $e^{-cL}+\Pp(|K_\iota|<|K_{\iota+j}|,\ 1\le j\le n)$ for $L\ge L_0$, and for $L<L_0$ the bound holds after enlarging $C$.
By Lemma~\ref{lem:renewal}(b), $(K_{\iota+j})_{j\ge1}$ are i.i.d.\ with $\Pp(|K_{\iota+j}|>t)=1-\mathsf F(t)$ and independent of $K_\iota$, which gives the middle expression.
By Lemma~\ref{lem:renewal}(c) and Lemma~\ref{lem:unif},
\[
\E\big[(1-\mathsf F(|K_\iota|))^n\big]=\int p_F(G+1)(1-\mathsf F(|K|))^n\,\dd\nu\le\frac{t_0}{n+1}+\sum_{g\ge t_0}p_F^2(g+1)(1-p_F)^g
\]
for every integer $t_0\ge1$. With $t_0:=\lceil2\log L/\log(1/(1-p_F))\rceil$ the sum is at most $Ct_0L^{-2}$, and the bound is $C\log L/L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}\textup{\ref{A:iii}}]
Fix an edge $e$ and let $V$ be $V_L$ or the box formed by the columns of $R_{2L+1}$ (the same box). Let $L':=L-|x_e|-1$.
If $e\in E(C_x)$ with $x\in\Phi$, then for $L'\ge\ell$ the block of $x$ lies in $V$, $x\in\Phi_V$, and $\sat_e(\sigma^{(L)})=\sat_e(\tau)=\sat_e(\sigma^*)$.
Otherwise $e\in E_\iota$, $\iota=\iota(x_e)$. If $\iota\in I(V)$ and segment $\iota$ is not an exception for $\sigma^{(L)}$ (with respect to $\Phi_V$), then Lemma~\ref{lem:chain}(e) and the proof of \ref{A:i} give $\sat_e(\sigma^{(L)})=\sat_e(\rho_\iota^{\sgn K_\iota})=\sat_e(\sigma^*)$.
By Lemma~\ref{lem:chain}(a)--(d), an exception at $\iota$ requires $|K_\iota|<|K_i|$ for all $i\in I(V)\setminus\{\iota\}$ (on the ring, also less than $|K'_M|$, which we drop); with free ends it is impossible.
On $\{\iota\in I(V)\}$ the ring has $M\ge2$ forced columns.
By Proposition~\ref{prop:weakest} with $L'$ in place of $L$,
\[
\Pp\big(\sat_e(\sigma^{(L)})\ne\sat_e(\sigma^*)\big)\le2(1-p_F)^{\lfloor L'/b\rfloor-1}+C\frac{\log L'}{L'}\ \longrightarrow\ 0,
\]
with only the first term for free ends. For an end condition $\gamma_L$ independent of $J$ the argument applies conditionally on $\gamma_L$. A union bound over $e\in A$ finishes the proof.
Under (R), the pattern of Lemma~\ref{lem:tree} with a fixed sign class satisfies Lemma~\ref{lem:renewal}, so Proposition~\ref{prop:weakest} applies verbatim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}\textup{\ref{B:i}}]
Column $0$ is not forced, so $e_0\in E_0$, $\iota(0)=0$. By Lemma~\ref{lem:chain},
\[
\Ev_L\subset\{0\notin I(V_L)\}\cup\{0\in I(V_L),\ |K_0|<|K_i|\ \forall i\in I(V_L)\setminus\{0\}\},
\]
and Proposition~\ref{prop:weakest} with $x_e=0$, $x_1=-L$, $x_2=L$ gives $\Pp(\Ev_L)\le2(1-p_F)^{\lfloor L/b\rfloor-1}+C\log L/L\le C\log L/L$.
\end{proof}

\section{Boundary sensitivity: proof of Theorem B(ii)--(iii)}\label{sec:B}

Throughout Sections~\ref{sec:antic}--\ref{sec:Blower} we assume (G) and use the pattern of Lemma~\ref{lem:zone} with $a\le\delta_0$, $\ell=2k+1$, $\tau=+$; recall $\Tc=\sigma(\1_{F_m}:m\in\Z)$.

\subsection{Anti-concentration and small ball}\label{sec:antic}

\begin{lemma}[Anti-concentration]\label{lem:anticonc}
There is $C$ such that for every segment $i$ and $s>0$, $\Pp(|K_i|\le s\mid\Tc)\le C(G_i+1)s$. In particular $\nu(|K|\le s\mid G)\le C(G+1)s$.
\end{lemma}

\begin{proof}
Condition on $\Tc$, which fixes the segment's position and $G_i$.
For $f\in E_i$, the conditional law of $J_f$ given $\Tc$ and the other couplings has a density at most $C_g:=g_{\max}/\min(\mu(W),1-\mu(W))$: in an $F$-block it is $\mu(\cdot\mid W)$; in a non-$F$ block it is $\mu$ if another coupling of the block lies outside $W$ and $\mu(\cdot\mid W^c)$ otherwise; between blocks it is $\mu$.
As a function of $t=J_f$, with the other couplings fixed,
\[
\Hc_i^{s'}(t)=\min\big(R^{s'}_+-t,\ R^{s'}_-+t\big)\qquad(s'=\pm),
\]
where $R^{s'}_\pm$ is the minimum of the energy without the term of $f$ over admissible $\zeta$ with $\zeta_f=\pm1$ (the two constrained minimizers that define the critical droplet of $f$ in \cite[p.~8]{Ch} and \cite[\S3]{AH}).
So $K_i(t)=\frac12(\Hc_i^-(t)-\Hc_i^+(t))$ is piecewise linear with at most three pieces and slopes $\frac12(\rho^+_f-\rho^-_f)\in\{0,\pm1\}$, and the slope is nonzero exactly when $f\in\Wl_i(t)$.
On each piece of slope $\pm1$, $\{t:|K_i(t)|\le s\}$ is an interval of length at most $2s$, so $\mathrm{Leb}\{t:|K_i(t)|\le s,\ f\in\Wl_i(t)\}\le6s$ and $\Pp(|K_i|\le s,\ f\in\Wl_i\mid\Tc,(J_{f'})_{f'\ne f})\le6C_gs$.
Since $\Wl_i\ne\emptyset$ (Lemma~\ref{lem:segment}\ref{seg:a}), a union bound over the at most $C(G_i+1)$ edges of $E_i$ gives the claim; the statement for $\nu$ follows from Lemma~\ref{lem:renewal}(e).
\end{proof}

\begin{lemma}[Small ball]\label{lem:smallball}
Let $r:=a/(10k)$. For a segment $i$ with $G_i=0$, let $f_v$ ($v\in\Lambda$) be the $k$ horizontal edges joining its two $F$-blocks. On $\{|J_{f_v}|\le r\ \forall v\}$, $K_i=\sum_{v\in\Lambda}J_{f_v}$.
Consequently there are $c_\star,s_\star>0$ with $\Pp(|K_i|\le s\mid\Tc)\ge c_\star\min(s,s_\star)$ for such segments, and $\mathsf F(s)\ge p_Fc_\star\min(s,s_\star)$ for all $s>0$.
\end{lemma}

\begin{proof}
Let the blocks be $\mathcal B_m,\mathcal B_{m+1}$, so $c_i=c(m)$, $c_{i+1}=c(m+1)$, and every edge of $E_i$ is either a \emph{pattern edge} (inside $\mathcal B_m$ or $\mathcal B_{m+1}$, coupling in $W$) or one of the $f_v$.
For $s'=+$ let $\zeta^+\equiv+$; for $s'=-$ let $\zeta^-$ be $+$ on the columns of $\mathcal B_m$ and $-$ on those of $\mathcal B_{m+1}$. Both satisfy all pattern edges.
Let $\zeta$ have the same end values as $\zeta^{s'}$ and let $D\ne\emptyset$ be the set where they differ, $D\subset S_i$.
Let $n_p$ and $n_f$ be the numbers of pattern edges and of edges $f_v$ in $\partial D$.
If $f_v\in\partial D$, one endpoint of $f_v$ lies in $D$ and, along row $v$ between that endpoint and the forced column of the same block (which is not in $D$), some horizontal pattern edge of row $v$ lies in $\partial D$; distinct $v$ give distinct rows, so $n_p\ge n_f$.
Also $n_p\ge1$: if $D$ meets the columns of $\mathcal B_m$, say, and $n_p=0$, then $D$ contains every site joined to $D$ by a pattern edge; these columns together with $C_{c_i}$ are connected through pattern edges, so $D$ would contain $C_{c_i}$, which is impossible.
By \eqref{eq:flip},
\[
H(\zeta)-H(\zeta^{s'})\ \ge\ 2n_p(a-\eta)-2n_fr\ \ge\ 2n_p\big(a-\eta-a/(10k)\big)>0,
\]
since $\eta<a/(4k+1)\le a/5$. So $\rho_i^{s'}=\zeta^{s'}$, and the two references differ only on the $f_v$, which gives $2K_i=\sum_v2J_{f_v}$.

For the small-ball bound, the $J_{f_v}$ are independent of $\Tc$ with law $\mu$, and $r\le\delta_0$.
Condition on $J_{f_v}\in[-r/(4k),r/(4k)]$ for $v\ne v_1$, an event of probability at least $(g_{\min}r/(2k))^{k-1}$; then $y:=\sum_{v\ne v_1}J_{f_v}\in[-r/4,r/4]$, and $\{t:|t+y|\le s,|t|\le r\}$ contains an interval of length $\min(2s,r/2)$, on which $J_{f_{v_1}}$ has density at least $g_{\min}$.
This gives $\Pp(|K_i|\le s\mid\Tc)\ge c_\star\min(s,s_\star)$, and $\mathsf F(s)\ge\nu(G=0)\,c_\star\min(s,s_\star)$.
\end{proof}

\subsection{The upper bound in Theorem B(ii)}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:B}\textup{\ref{B:ii}}]
Let $e$ be $e_0$ or a column edge of $C_0$; in both cases $e\in E_0$, and Lemma~\ref{lem:chain} gives, as in the proof of \ref{B:i}, $\Pp(\Ev_L(e))\le2(1-p_F)^{\lfloor L/b\rfloor-1}+e^{-cL}+\E[(1-\mathsf F(|K_0|))^{n}]$ with $n=n_L$.
By Lemma~\ref{lem:smallball}, $(1-\mathsf F(t))^n\le(1-p_Fc_\star s_\star)^n+e^{-p_Fc_\star nt}$.
For $X\ge0$ and $\lambda>0$, $\E e^{-\lambda X}=\int_0^\infty\lambda e^{-\lambda t}\Pp(X\le t)\,\dd t$; by Lemma~\ref{lem:anticonc} and Lemma~\ref{lem:renewal}(c),
\[
\E\big[e^{-p_Fc_\star n|K_0|}\,\big|\,G_0\big]\le\int_0^\infty\lambda e^{-\lambda t}\,C(G_0+1)t\,\dd t=\frac{C(G_0+1)}{p_Fc_\star n}\qquad(\lambda=p_Fc_\star n).
\]
Since $\E[G_0+1]<\infty$, $\Pp(\Ev_L(e))\le C/L$.
\end{proof}

\subsection{The lower bound in Theorem B(ii)}\label{sec:Blower}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:B}\textup{\ref{B:ii}}]
By Lemma~\ref{lem:positive}, $\Pp(\Ev_L)>0$ for every $L\ge1$, so it suffices to prove $\Pp(\Ev_L)\ge c/L$ for $L\ge L_0$.

\emph{Averaging.}
For $y\in\Z$ let $V^y:=\{y-L,\dots,y+L\}\times\Lambda$, $f_y:=h_{y,v}$, and let $\Ev^y$ be the event $\Ev_L(f_y)$ for the box $V^y$. By translation invariance of the law of $J$, $\Pp(\Ev^y)=\Pp(\Ev_L)$.
Put $\mathbb W:=[-11L/8,11L/8]$ and $\mathbb M:=[-L/8,L/8]$ (sets of columns); for $|y|\le L/4$, $V^y$ has columns in $[-5L/4,5L/4]\subset\mathbb W$.
We construct an event $\mathcal A$ with $\Pp(\mathcal A)\ge c$ on which $\Ev^{y}$ holds for some $|y|\le L/8$. Then
\[
(L/2+1)\,\Pp(\Ev_L)\ \ge\ \E\sum_{|y|\le L/4}\1_{\Ev^y}\ \ge\ \Pp(\mathcal A)\ \ge\ c .
\]

\emph{The event.} Call a segment a $\mathbb W$-segment if its columns $[c_i,c_{i+1}]$ meet $\mathbb W$, and an $\mathbb M$-segment if $[c_i,c_{i+1}]\subset\mathbb M$. Let $\bar C$ be large, and
\begin{itemize}
\item $\mathcal A_1$: every run of $\lceil \bar C\log L\rceil$ consecutive grid blocks in $[-2L,2L]$ contains an $F$-block;
\item $\mathcal A_2$: the $\mathbb W$-segment $j^\circ$ minimizing $|K_j|$ over all $\mathbb W$-segments is an $\mathbb M$-segment;
\end{itemize}
and $\mathcal A:=\mathcal A_1\cap\mathcal A_2$. The minimizer is a.s.\ unique by Lemma~\ref{lem:segment}\ref{seg:a}.

\emph{On $\mathcal A$, $\Ev^{y}$ holds for some $|y|\le L/8$.}
By Lemma~\ref{lem:segment}\ref{seg:a}, $\Wl_{j^\circ}$ contains a horizontal edge $f_{y_0}$ of row $v$, and $|y_0|\le L/8$. Fix $y:=y_0$ and $V:=V^{y}$, and write $\sigma^1,\sigma^2$ for the ground states on $V$ with end conditions $\gamma^1:=\sigma^*|_{C_{y-L}\cup C_{y+L}}$ and $\gamma^2:=(\sigma^*$ on $C_{y-L}$, $-\sigma^*$ on $C_{y+L})$.
Since $\sigma^*$ is a ground state, $\sigma^1=\sigma^*|_V$.
For $L$ large, the blocks of $c_{j^\circ},c_{j^\circ+1}$ lie in $V$, so $j^\circ\in I(V)$; and $j^\circ$ minimizes $|K_j|$ over $I(V)$, since every complete segment of $V$ is a $\mathbb W$-segment.
Let $\sigma^{\mathrm{alt}}$ equal $\sigma^*$ on the columns $\le c_{j^\circ}$, $-\sigma^*$ on the columns $\ge c_{j^\circ+1}$, and the minimizer on $S_{j^\circ}$; it has end values $\gamma^2$ and, by Lemma~\ref{lem:segment}\ref{seg:b}, $H_V(\sigma^{\mathrm{alt}})-H_V(\sigma^*)=2|K_{j^\circ}|$.

Let $c_{\mathrm f}<c_{\mathrm l}$ be the first and last columns of $\Phi_V$, and let $\omega:=\sigma^2\sigma^*$ (sitewise product), which is constant on each column of $\Phi_V$, $+$ on $C_{y-L}$ and $-$ on $C_{y+L}$.
Split $E(V)$ into the left piece (edges with both endpoints in the columns $[y-L,c_{\mathrm f}]$, except $E(C_{c_{\mathrm f}})$), the complete segments, the column edges of $\Phi_V$, and the right piece.
On the left piece, both $\sigma^2$ and $\sigma^*$ are minimizers given their values on $C_{y-L}$ and $C_{c_{\mathrm f}}$ (Lemma~\ref{lem:strict}); so the energy difference $H(\sigma^2)-H(\sigma^*)$ there is $0$ if $\omega|_{C_{c_{\mathrm f}}}=+$, and equals the difference $\Delta_{\mathrm{left}}$ of the minimal energies of the left piece with end values $(\sigma^*,-\sigma^*)$ and $(\sigma^*,\sigma^*)$ if $\omega|_{C_{c_{\mathrm f}}}=-$.
Similarly the right piece contributes $0$ or $\Delta_{\mathrm{right}}$, each complete segment $0$ or $2|K_j|$ (Lemma~\ref{lem:segment}\ref{seg:b}), and the column edges $0$.

\emph{Claim: $\Delta_{\mathrm{left}}>2|K_{j^\circ}|$, and likewise $\Delta_{\mathrm{right}}>2|K_{j^\circ}|$.}
Let $c^-$ be the largest forced column $<y-L$ in infinite volume. Let $\zeta$ equal $\sigma^*$ on the columns $[c^-,y-L]$, and on $[y-L,c_{\mathrm f}]$ the minimizer of the left piece with end values $\sigma^*$ on $C_{y-L}$ and $-\sigma^*$ on $C_{c_{\mathrm f}}$; the two agree on $C_{y-L}$.
Then $H_{c^-,c_{\mathrm f}}(\zeta)-H_{c^-,c_{\mathrm f}}(\sigma^*)=\Delta_{\mathrm{left}}$, because the edges of $E(c^-,c_{\mathrm f})$ outside the left piece have both endpoints in the columns $[c^-,y-L]$, where $\zeta=\sigma^*$.
Since $\zeta$ equals $\sigma^*$ on $C_{c^-}$ and $-\sigma^*$ on $C_{c_{\mathrm f}}$,
\[
\Delta_{\mathrm{left}}\ \ge\ \Delta':=\min\{H_{c^-,c_{\mathrm f}}(\xi):\ \xi=\sigma^*\text{ on }C_{c^-},\ \xi=-\sigma^*\text{ on }C_{c_{\mathrm f}}\}-H_{c^-,c_{\mathrm f}}(\sigma^*).
\]
The forced columns $c''$ strictly between $c^-$ and $c_{\mathrm f}$ (blocks that stick out of $V$; there is at most one) are at distance at least $b$ from both $c^-$ and $c_{\mathrm f}$, so their blocks lie in $[c^-,c_{\mathrm f}]$ with open interiors in $S(c^-,c_{\mathrm f})$. The minimizer $\xi$ is a ground state in the box $[c^-,c_{\mathrm f}]\times\Lambda$ with end condition, so by Definition~\ref{def:pattern} these columns are forced for $\xi$, and by Lemma~\ref{lem:segment}\ref{seg:b} $\xi$ equals $\pm\rho^{\pm}$ on each infinite-volume segment between $c^-$ and $c_{\mathrm f}$.
As $\xi\sigma^*$ passes from $+$ to $-$, an odd number of these segments are reversed relative to $\sigma^*$, each at cost $2|K_j|$; hence $\Delta'\ge2\min|K_j|$ over these segments.
On $\mathcal A_1$, $c^-\ge y-L-b(\lceil \bar C\log L\rceil+2)>-11L/8$ and $c_{\mathrm f}\le y-L+b(\lceil \bar C\log L\rceil+2)<-L/8$ for large $L$, so these are $\mathbb W$-segments different from $j^\circ$, and $\min|K_j|>|K_{j^\circ}|$. The right piece is symmetric.

\emph{Conclusion.}
By the claim, all four kinds of contributions are nonnegative.
If $\omega|_{C_{c_{\mathrm f}}}=-$, then $H_V(\sigma^2)-H_V(\sigma^*)\ge\Delta_{\mathrm{left}}>2|K_{j^\circ}|=H_V(\sigma^{\mathrm{alt}})-H_V(\sigma^*)$, contradicting the minimality of $\sigma^2$; similarly $\omega|_{C_{c_{\mathrm l}}}=-$.
So $\omega$ changes sign an odd number of times along the complete segments, and by Lemma~\ref{lem:chain}(a)--(b) exactly once, at the minimizer of $|K_j|$ over $I(V)$, which is $j^\circ$.
By Lemma~\ref{lem:chain}(e), $\sat_{f_{y_0}}(\sigma^2)\ne\sat_{f_{y_0}}(\sigma^1)$, so $\Ev^{y_0}$ holds.

\emph{$\Pp(\mathcal A)\ge c$.}
There are at most $4L$ runs in $\mathcal A_1$, so $\Pp(\mathcal A_1^c)\le4L(1-p_F)^{\bar C\log L}\to0$ if $\bar C\log(1/(1-p_F))>1$.
Let $n_{\mathbb M}$ be the number of $m$ such that $F_m\cap F_{m+1}$ occurs and $\mathcal B_m\cup \mathcal B_{m+1}\subset\mathbb M\times\Lambda$; each such $m$ gives an $\mathbb M$-segment with $G=0$.
The indicators of $F_m\cap F_{m+1}$ are $1$-dependent with mean $p_F^2$, and there are at least $L/(4b)-3$ admissible $m$, so by Chebyshev's inequality $\Pp(n_{\mathbb M}\ge \hat cL)\to1$ with $\hat c:=p_F^2/(16b)$.
Both events are $\Tc$-measurable.
Conditionally on $\Tc$, the $K_j$ are independent (Lemma~\ref{lem:renewal}(e)).
Let $s:=1/L$.
On $\mathcal A_1\cap\{n_{\mathbb M}\ge \hat cL\}$, Lemma~\ref{lem:smallball} gives
\[
\Pp\big(\exists\,\mathbb M\text{-segment }j\text{ with }G_j=0,\ |K_j|<s\ \big|\ \Tc\big)\ge1-(1-c_\star s)^{\hat cL}\ge1-e^{-c_\star\hat c}.
\]
On $\mathcal A_1$ every $\mathbb W$-segment has $G_j\le \bar C\log L$, and $\sum_j(G_j+1)\le3L/b$ over $\mathbb W$-segments for large $L$. By Lemma~\ref{lem:anticonc}, with $1-x\ge e^{-2x}$ for $x\le1/2$,
\[
\Pp\big(|K_j|\ge s\text{ for every }\mathbb W\text{-segment }j\text{ that is not an }\mathbb M\text{-segment}\ \big|\ \Tc\big)\ge\prod_j\big(1-C(G_j+1)s\big)\ge e^{-6C/b}.
\]
The two events involve disjoint sets of segments and together imply $\mathcal A_2$. Hence $\Pp(\mathcal A)\ge\Pp(\mathcal A_1\cap\{n_{\mathbb M}\ge \hat cL\})(1-e^{-c_\star\hat c})e^{-6C/b}\ge c$ for $L\ge L_0$.
\end{proof}

\subsection{The symmetric lower bound, Theorem B(iii)}\label{sec:Biii}

We follow the proof of \cite[Thm.~7]{Ch} in \cite[\S2.7, pp.~23--25]{Ch}. The only change is that, on a strip, the second path wraps around the ring and has length $96L'$ instead of at most $16L'$, where $L'=2L$ plays the role of Chatterjee's side length $L$.

\begin{proof}[Proof of Theorem~\ref{thm:B}\textup{\ref{B:iii}}]
Let $L':=2L$ and consider the ring $R_N$ with $N:=100L'$ columns, identified with $\{-50L',\dots,50L'-1\}$, with i.i.d.\ couplings of law $\mu$. By Lemma~\ref{lem:strict} its ground state $\sigma$ is unique up to a global flip.
Let $U$ be the set of columns $[-L',L']$ (times $\Lambda$), $S_1$ the $k$ horizontal edges between columns $-L'-1$ and $-L'$, and $S_2$ those between $L'$ and $L'+1$, so that $\partial U=S_1\cup S_2$.
Let $J'$ be $J$ with the signs flipped on $S_1$, $J''$ be $J$ with the signs flipped on $S_1\cup S_2$, and $\sigma',\sigma''$ the corresponding ring ground states.
Put $z_0:=(0,v)$ and $z:=(4L',v)$; we write $z$ rather than Chatterjee's $k$, which here denotes $|\Lambda|$.

$J''_e=J_e\epsilon_x\epsilon_y$ with $\epsilon=-1$ on $U$ and $+1$ elsewhere, so $\sigma''=\pm\epsilon\sigma$ and $\sigma''_{z_0}\sigma''_z=-\sigma_{z_0}\sigma_z$, since $z_0\in U$ and $z\notin U$.

Let $P_1$ be the path of the $4L'$ horizontal edges of row $v$ from $z_0$ to $z$ to the right, and $P_2$ the path of the $N-4L'=96L'$ horizontal edges of row $v$ from $z_0$ to $z$ to the left, around the ring.
For an edge $f=h_{x,v}$ of $P_1\cup P_2$ let $V^f:=\{x-L,\dots,x+L\}\times\Lambda$, a translate of $V_L$, and $Q_f$ the event $\Ev_L(f)$ for the box $V^f$ with the ring couplings.
For $f\in P_1$ ($0\le x<4L'$), $V^f$ lies in the columns $[-L'/2,4.5L']$ and contains no edge of $S_1$; for $f\in P_2$ ($x\in[4L',N-1]$ modulo $N$), $V^f$ lies in the columns $[3.5L',N+L'/2-1]$ modulo $N$ and contains no edge of $S_2$.
The restriction of a ring ground state to $V^f$ is the ground state on $V^f$ with its own values on the end columns as end condition. Hence, for $f\in P_1$, $J=J'$ on $E(V^f)$, and $\sigma_f\ne\sigma'_f$ implies $\sat_f$ differs between two end conditions, that is, $Q_f(J)$. Since the ring couplings on $E(V^f)$ are i.i.d.\ with law $\mu$, $\Pp(Q_f(J))=\Pp(\Ev_L)$.
If $\sigma_{z_0}\sigma_z\ne\sigma'_{z_0}\sigma'_z$ then $\sigma_f\ne\sigma'_f$ for some $f\in P_1$, so
\[
4L'\,\Pp(\Ev_L)\ \ge\ \sum_{f\in P_1}\Pp(\sigma_f\ne\sigma'_f)\ \ge\ \Pp(\sigma_{z_0}\sigma_z\ne\sigma'_{z_0}\sigma'_z).
\]
For $f\in P_2$, $J'=J''$ on $E(V^f)$, and $\sigma'_f\ne\sigma''_f$ implies $Q_f(J')$. As $\mu$ is symmetric, $J'$ has the same law as $J$, so $\Pp(Q_f(J'))=\Pp(\Ev_L)$ and $96L'\,\Pp(\Ev_L)\ge\Pp(\sigma'_{z_0}\sigma'_z\ne\sigma''_{z_0}\sigma''_z)$.
Adding, and using $\sigma''_{z_0}\sigma''_z=-\sigma_{z_0}\sigma_z$,
\[
2\cdot96L'\,\Pp(\Ev_L)\ \ge\ \Pp(\sigma_{z_0}\sigma_z\ne\sigma''_{z_0}\sigma''_z)=1,
\]
so $\Pp(\Ev_L)\ge1/(192L')=1/(384L)$.
\end{proof}

\section{Chaos: proof of Theorem C}\label{sec:chaos}

\subsection{The bond overlap}

\begin{proof}[Proof of Theorem~\ref{thm:C}\textup{\ref{C:i}}]
Let $e=xy$. Since $J_e\ne0$ a.s., $\sigma_e=\sgn(J_e)(2\sat_e(\sigma)-1)$, and likewise for $\sigma'$ with $J'_e$.
By the proof of Theorem~\ref{thm:A}\ref{A:iii}, $\epsilon_L:=\Pp(\sat_e(\sigma)\ne\sat_e(\sigma^*(J)))\to0$ (at rate $C\log L/L$, and exponentially fast with free ends), and, since $J'$ has the same law as $J$, also $\epsilon'_L:=\Pp(\sat_e(\sigma')\ne\sat_e(\sigma^*(J')))\to0$; the end conditions are independent of $(J,J')$. Hence
\[
\big|\E[\sigma_e\sigma'_e]-\E[\sigma^*_e(J)\sigma^*_e(J')]\big|\le2\epsilon_L+2\epsilon'_L\to0,
\]
so $q(p)=\E[\sigma^*_e(J)\sigma^*_e(J')]$ for all three choices.

\emph{Resampling.} Let $\mathrm{Win}(J)$ be the set of edges joining columns in $[c_{\iota}-\ell,c_{\iota+1}+\ell]$, $\iota=\iota(x_e)$ (with the obvious change if $e$ is a column edge of a forced column), which contains the two $F$-blocks and the intermediate blocks. If no edge of $\mathrm{Win}(J)$ is resampled, then $J'=J$ on $\mathrm{Win}(J)$, the block types inside $\mathrm{Win}(J)$ agree, and by Theorem~\ref{thm:A}\ref{A:ii} $\sigma^*_e(J')=\sigma^*_e(J)$.
The resampling coins are independent of $J$, so
\[
1-q(p)=2\Pp(\sigma^*_e(J)\ne\sigma^*_e(J'))\le2p\,\E|\mathrm{Win}(J)|\le Cp\,\E[G_\iota+2]\le Cp .
\]

\emph{OU.} Let $\mu$ be centred Gaussian; it satisfies (H), and we use the pattern of Lemma~\ref{lem:zone}. Almost surely no coupling equals $a\pm\eta$, so there is a random $\delta>0$ such that every $\tilde J$ with $\max_{f\in\mathrm{Win}(J)}|\tilde J_f-J_f|<\delta$ has the same block types on the blocks of $\mathrm{Win}(J)$, hence the same window, and the same minimizers $\rho^\pm_\iota$ and sign of $K_\iota$, because the finitely many energy differences on $\mathrm{Win}(J)$ are nonzero (Lemma~\ref{lem:strict}).
As $p\to0$, $J^{(p)}=(1-p)J+\sqrt{2p-p^2}J''\to J$ on the finite set $\mathrm{Win}(J)$, so $\sigma^*_e(J^{(p)})=\sigma^*_e(J)$ for all small $p$, and bounded convergence gives $q(p)\to1$.
This is the mechanism of \cite[\S1.2]{AH}: $\sigma^*_e$ is constant on an open event that depends on finitely many couplings.

For Gaussian couplings both perturbations apply, and on $R_{2L+1}$
\[
\lim_{p\to0}\lim_{L\to\infty}\E[\sigma_x\sigma_y\sigma'_x\sigma'_y]=\lim_{p\to0}q(p)=1.\qedhere
\]
\end{proof}

\subsection{The site overlap}

Assume (G), fix the pattern of Lemma~\ref{lem:zone} with $a\le\delta_0$, and let $r:=a/(10k)$.
The pairs $(J_f,J'_f)$ are i.i.d.\ over edges for both perturbations.
Call $\mathcal B_m$ a \emph{common block} if $F_m(J)\cap F_m(J')$ occurs; this is a product event for the pairs, of probability $p_{\mathrm{com}}$.
Lemma~\ref{lem:renewal} holds for the pair process with common blocks in place of $F$-blocks (its proof uses only independence over edges and the product structure); in this subsection $G_i$ and $d_i$ denote the gaps and lengths of the \emph{common segments}, between consecutive \emph{common forced columns}.
By Lemma~\ref{lem:zone} applied to $J$ and to $J'$, the common forced columns whose blocks lie in $V_L$ are forced for both $\sigma$ and $\sigma'$.

For a common segment $i$ let $\varepsilon_i:=\sgn K_i(J)\,\sgn K_i(J')$, a function of the pair data of the segment, and
\[
\theta:=\Pp(\varepsilon_i=-1\mid G_i=0),\qquad\theta':=\min(\theta,1-\theta).
\]

\begin{lemma}[Common blocks]\label{lem:theta}
There are $c,C>0$ such that for all $p\in(0,1)$: $p_{\mathrm{com}}\ge c$; $\E[d^2]\le C$ for a typical common segment; $1-\theta\ge c$; $\theta\ge cp$ under resampling; and $\theta\ge c\sqrt p$ under the OU perturbation with $\mu$ centred Gaussian. In particular $\theta'\ge cp$, respectively $\theta'\ge c\sqrt p$.
\end{lemma}

\begin{proof}
Write $f_v$, $v\in\Lambda$, for the edges joining the two blocks of a common segment with $G=0$; their pairs $(J_{f},J'_{f})$ are independent of the block events, and by Lemma~\ref{lem:smallball} applied to $J$ and to $J'$, $K(J)=\sum_vJ_{f_v}$ when $\max_v|J_{f_v}|\le r$ and $K(J')=\sum_vJ'_{f_v}$ when $\max_v|J'_{f_v}|\le r$.

Under resampling, $\Pp(J_f\in A,J'_f\in A)=(1-p)\mu(A)+p\mu(A)^2\ge\mu(A)^2$ for every edge, so $p_{\mathrm{com}}\ge\mu(W)^{2|E(\mathcal B^{(b)})|}$ and $1-\theta\ge\Pp(J_{f_v},J'_{f_v}\in(0,r)\ \forall v)\ge\mu((0,r))^{2k}$.
For the OU perturbation, $(J_f,J'_f)$ is a centred Gaussian pair with correlation $1-p$; the probabilities of the corresponding events are continuous in $p\in[0,1]$ and positive at each $p$, hence bounded below.
The gaps are geometric with parameter $p_{\mathrm{com}}\ge c$, which bounds $\E[d^2]$.

\emph{Resampling, $\theta\ge cp$.} Fix $v_1\in\Lambda$ and consider the event that $J_{f_v},J'_{f_v}\in(0,r/(4k))$ for $v\ne v_1$, and that $f_{v_1}$ is resampled with $J_{f_{v_1}}\in(0,r/4)$ and $J''_{f_{v_1}}\in(-r,-r/2)$. Its probability is at least
\[
\mu\big((0,r/(4k))\big)^{2(k-1)}\cdot p\cdot\mu\big((0,r/4)\big)\,\mu\big((-r,-r/2)\big)\ \ge\ cp .
\]
On it, $\sum_vJ_{f_v}>0$ and $\sum_vJ'_{f_v}<-r/2+r/4<0$, and all couplings involved are at most $r$ in absolute value, so $\varepsilon=-1$.

\emph{OU, $\theta\ge c\sqrt p$.} Write $q:=\sqrt{2p-p^2}\ge\sqrt p$, $S:=\sum_vJ_{f_v}$, $S'':=\sum_vJ''_{f_v}$. For $p\le p_1:=r^2/32$ consider the event $\{S\in(0,\sqrt p),\ |J_{f_v}|\le r/2\ \forall v\}\cap\{S''<-1,\ |J''_{f_v}|\le2\ \forall v\}$. The first event has probability at least $c\sqrt p$: fix $v_1$, take $J_{f_v}\in[-r/(8k),r/(8k)]$ for $v\ne v_1$, and $J_{f_{v_1}}$ in an interval of length $\sqrt p\le r/4$ contained in $[-r/2,r/2]$, on which its density is at least $g_{\min}$. The second has probability at least $c$, for instance via $J''_{f_{v_1}}\in(-2,-3/2)$ and $J''_{f_v}\in(-1/(2k),0)$ for $v\ne v_1$. The two events are independent. On their intersection, $|J'_{f_v}|\le r/2+2\sqrt{2p}\le r$ and
\[
\textstyle\sum_vJ'_{f_v}=(1-p)S+qS''<(1-p)\sqrt p-q<0,
\]
because $q^2=2p-p^2>(1-p)^2p$ for $p\in(0,1)$. So $\varepsilon=-1$. For $p\in(p_1,1)$, $\theta\ge\Pp(J_{f_v}\in(0,r/k),\ J'_{f_v}\in(-r/k,0)\ \forall v)$, which is continuous and positive on $[p_1,1]$, hence at least $c\ge c\sqrt p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}\textup{\ref{C:ii}}]
\emph{Lower bound.} Under resampling, with probability $(1-p)^{|E(V_L)|}$ no edge of $V_L$ is resampled; then $\sigma'=\pm\sigma$ and $R^2=1$.
Since $|E(V_L)|\le CL$, if $Lp_L\le M$ along a subsequence then $\E R^2\ge(1-M/L)^{CL}\to e^{-CM}>0$ along it; with the upper bound this gives the equivalence.

\emph{Decomposition.} The event that $V_L$ contains no common block has probability at most $e^{-cL}$, and $R^2\le1$, so it contributes at most $C/L^2$; we work on its complement. Let $c'_1<\dots<c'_{N'+1}$ be the common forced columns with blocks in $V_L$, let $S'_i$ be the set of sites strictly between $c'_i$ and $c'_{i+1}$, and write $\sigma|_{C_{c'_i}}=s_i\tau$, $\sigma'|_{C_{c'_i}}=s'_i\tau$. With free ends there are no exceptions for either chain (Lemma~\ref{lem:chain}(c)), so $s_{i+1}=s_i\sgn K_i(J)$, $s'_{i+1}=s'_i\sgn K_i(J')$, and by Lemma~\ref{lem:segment}\ref{seg:b} $\sigma=s_i\rho_i^{\sgn K_i(J)}(J)$ and $\sigma'=s'_i\rho_i^{\sgn K_i(J')}(J')$ on $[c'_i,c'_{i+1}]\times\Lambda$, where $\rho_i,K_i$ refer to the common segment.
Let $\omega_i:=s_is'_i$, so that $\sigma\sigma'\equiv\omega_i$ on $C_{c'_i}$ and $\omega_{i+1}=\omega_i\varepsilon_i$, and let
\[
Y_i:=\sum_{z\in S'_i\cup C_{c'_{i+1}}}\rho^{\sgn K_i(J)}_{i,z}(J)\,\rho^{\sgn K_i(J')}_{i,z}(J'),
\]
a function of the pair data of the common segment with $|Y_i|\le kd_i$. Then
\[
|V_L|R=\sum_{i=1}^{N'}\omega_iY_i+\Theta,
\]
where $\Theta$ is the contribution of $C_{c'_1}$ and of the sites outside $[c'_1,c'_{N'+1}]$, with $|\Theta|\le k(c'_1+L+1)+k(L-c'_{N'+1}+1)$ and $\E\Theta^2\le C$ uniformly in $L$ and $p$ (Lemma~\ref{lem:renewal}(d) for the pair process and Lemma~\ref{lem:theta}).

\emph{Second moment.} Condition on the positions of all common forced columns (equivalently, on the first one and all gaps); then $N'$ is fixed and, by Lemma~\ref{lem:renewal}(e), the pair data of distinct common segments are independent with laws depending only on their gaps.
For $i<j$, $\omega_i\omega_jY_iY_j=(Y_i\varepsilon_i)\big(\prod_{i<m<j}\varepsilon_m\big)Y_j$, so
\[
\big|\E[\omega_i\omega_jY_iY_j\mid\text{positions}]\big|\le k^2d_id_j\prod_{i<m<j}\big|\E[\varepsilon_m\mid G_m]\big|\le k^2d_id_j(1-2\theta')^{N_0(i,j)},
\]
where $N_0(i,j):=\#\{i<m<j:G_m=0\}$ and $|\E[\varepsilon\mid G=0]|=|1-2\theta|=1-2\theta'$.
Number the common segments $1,2,\dots$ from $c'_1$ onwards, as in Lemma~\ref{lem:renewal}(d), so that their gaps are i.i.d.\ with $\Pp(G=0)=p_{\mathrm{com}}$ and $N_0(i,j)$ is binomial; since $N'\le2L+1$, summing over $i,j\le2L+1$ bounds the sum over $i,j\le N'$, and
\[
\E\Big(\sum_{i=1}^{N'}\omega_iY_i\Big)^2\le k^2\sum_{i,j\le 2L+1}\E\big[d_id_j(1-2\theta')^{N_0(i,j)}\big]\le Ck^2L\Big(\E d^2+(\E d)^2\sum_{m\ge0}(1-2\theta'p_{\mathrm{com}})^m\Big)\le\frac{CL}{\theta'} .
\]
Hence $\E R^2\le2|V_L|^{-2}(CL/\theta'+C)\le C/(L\theta')+C/L^2$.
Lemma~\ref{lem:theta} gives $\E R^2\le C/(Lp)+C/L^2$ under resampling, and $\E R^2\le C/(L\sqrt p)+C/L^2\le C/(L\sqrt p)$ under OU.
\end{proof}

\begin{remark}[End columns, Gaussian couplings]\label{rem:chatterjee}
With fixed ($J$-independent) end conditions and Gaussian couplings, Chatterjee's Theorem~1 \cite[p.~4]{Ch} applies to $V_L$ with $B=B_L$: the number of sites within graph distance $r\ge1$ of a site is at most $3kr$, and the number within distance $r$ of $B_L$ is at most $2k(r+1)\le2|B_L|r$, so his hypotheses hold with $\alpha=3k$, $\beta=1$, $\gamma=2$, $\delta=1$. With $V_L^\circ:=V_L\setminus B_L$, $|V_L^\circ|=(2L-1)k$ and $|B_L|=2k$ it gives, for his normalization over interior sites, $\E R^2\le C(1/(Lp)+1/(Lp)^2)$ under both perturbations.
\end{remark}

\section{Central limit theorems: proof of Theorems D and D\texorpdfstring{$'$}{'}}\label{sec:clt}

\begin{lemma}[Anscombe]\label{lem:anscombe}
Let $(X_i)_{i\ge1}$ be i.i.d.\ with mean $0$ and variance $\varsigma^2<\infty$, $S_m:=\sum_{i\le m}X_i$, and let $N(n)$ be nonnegative integer random variables with $N(n)/n\to\lambda\in(0,\infty)$ in probability. Then $S_{N(n)}/\sqrt n\Rightarrow\mathcal N(0,\lambda\varsigma^2)$.
\end{lemma}

This is Anscombe's theorem \cite{An} (see also \cite{Re}); no independence between $N(n)$ and the $X_i$ is needed. We include the short proof.

\begin{proof}
Let $n_0:=\lfloor\lambda n\rfloor$ and $\epsilon\in(0,\lambda/2)$. By Kolmogorov's maximal inequality, applied to $X_{n_0+1},X_{n_0+2},\dots$ and to $X_{n_0},X_{n_0-1},\dots$,
\[
\Pp\Big(\max_{|m-n_0|\le\epsilon n}|S_m-S_{n_0}|>\delta\sqrt n\Big)\le\frac{2\epsilon n\varsigma^2}{\delta^2n}=\frac{2\epsilon\varsigma^2}{\delta^2}.
\]
Hence $\Pp(|S_{N(n)}-S_{n_0}|>\delta\sqrt n)\le\Pp(|N(n)-n_0|>\epsilon n)+2\epsilon\varsigma^2/\delta^2$; letting $n\to\infty$ and then $\epsilon\to0$ shows $(S_{N(n)}-S_{n_0})/\sqrt n\to0$ in probability. The classical central limit theorem gives $S_{n_0}/\sqrt n\Rightarrow\mathcal N(0,\lambda\varsigma^2)$, and Slutsky's lemma concludes.
\end{proof}

\subsection{Proof of Theorem D}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
By Lemma~\ref{lem:gauge} assume $\mu((0,\infty))>0$ and use the pattern of Lemma~\ref{lem:zone}.
Let $c_1<c_2<\cdots$ be the forced columns whose blocks lie in $[1,\infty)$; by Lemma~\ref{lem:renewal}(d) the data of the segments $(c_i,c_{i+1})$, $i\ge1$, are i.i.d.\ with law $\nu$, and $c_1$ has an exponential tail.
For a forced column $c$ let $\kappa_c:=-\sum_{uv\in E(\Lambda)}J_{(c,u)(c,v)}\tau_u\tau_v$ be the energy of its column edges in the configurations $\pm\tau$, and put
\[
Y_i:=\min(\Hc_i^+,\Hc_i^-)+\kappa_{c_{i+1}},\qquad d_i:=c_{i+1}-c_i,
\]
so that $(d_i,Y_i)_{i\ge1}$ are i.i.d.
On the event $\{c_1+\ell\le n\}$, whose probability tends to $1$, let $N(n):=\max\{m\ge0:\ c_{m+1}+\ell\le n\}$, so that $c_1,\dots,c_{N(n)+1}$ are the forced columns of $V^{(n)}$; since we prove convergence in distribution, events of vanishing probability can be ignored.
By the strong law for renewal processes, $N(n)/n\to1/\E d$ almost surely.

\emph{Decomposition.} By Lemma~\ref{lem:chain}(c) the free-end ground state has no exceptions, so by Lemma~\ref{lem:segment}\ref{seg:b} it has energy $\min(\Hc_i^+,\Hc_i^-)$ on each $E_i$, $i\le N(n)$. Every edge of $V^{(n)}$ lies in the left piece (edges with an endpoint in the columns $[1,c_1)$), in some $E_i^+$, in $E(C_{c_1})$, or in the right piece (edges with an endpoint in the columns $(c_{N(n)+1},n]$). On each piece the ground state is the minimizer given its value $\pm\tau$ on the adjacent forced column, and by flip symmetry the minimal energy does not depend on the sign. Hence
\[
\Hc_n=\mathcal L+\kappa_{c_1}+\sum_{i=1}^{N(n)}Y_i+\mathcal R_n,
\]
where $\mathcal L$ is the minimal energy of the left piece and $\mathcal R_n$ that of the right piece. Writing $e_\infty:=\E Y/\E d$ and $X_i:=Y_i-e_\infty d_i$,
\[
\Hc_n-e_\infty n=\sum_{i=1}^{N(n)}X_i+e_\infty\big(c_{N(n)+1}-c_1-n\big)+\mathcal L+\kappa_{c_1}+\mathcal R_n .
\]

\emph{Moments.} Let $Z_i:=\sum_{f\in E_i^+}|J_f|$. Conditionally on the block types, a coupling has law $\mu(\cdot\mid W)$ in an $F$-block, law $\mu$ between blocks, and in a non-$F$ block $\E[J_f^2\mid\Tc]\le\E[J_f^2]/\Pp(F_m^c)$; hence $\E[J_f^2\mid\Tc]\le C\int x^2\,\mu(\dd x)$. With $|E_i^+|\le C(G_i+1)$ and the Cauchy--Schwarz inequality, $\E Z_i^2\le C\,\E(G+1)^2<\infty$. Since $|Y_i|\le Z_i$, $\E Y^2<\infty$, and $\E d^2<\infty$.

\emph{Remainders.} The quantities $\mathcal L$, $\kappa_{c_1}$ and $c_1$ do not depend on $n$. The right piece lies in the columns from $c_{N(n)+1}+1$ to $c_{N(n)+2}+\ell$, so $|\mathcal R_n|\le Z_{N(n)+1}+Z'_{N(n)+2}$, where $Z'_i$ is the sum of $|J_f|$ over the edges of the block of $c_i$, and $0\le n-c_{N(n)+1}\le d_{N(n)+1}+\ell$. We have $N(n)+2\le n+2$, and the identically distributed variables $X_i':=Z_i+Z'_i+d_i$ ($i\ge2$) have a finite second moment, so by a union bound and Chebyshev's inequality
\[
\Pp\Big(\max_{2\le i\le n+2}X'_i>\epsilon\sqrt n\Big)\le\frac{(n+1)\,\E\big[X'^2\1\{X'>\epsilon\sqrt n\}\big]}{\epsilon^2n}\to0
\]
for every $\epsilon>0$. So the remainders are $o_P(\sqrt n)$.

\emph{Limit.} Lemma~\ref{lem:anscombe} with $\lambda=1/\E d$ gives $(\Hc_n-e_\infty n)/\sqrt n\Rightarrow\mathcal N(0,s^2)$ with $s^2:=\Var(Y-e_\infty d)/\E d$.

\emph{$s^2>0$.} Condition on $G_1$ and, on $\{G_1=0\}$ (where $d_1=b$), on all couplings of segment $1$ except one fixed edge $f$ joining its two $F$-blocks; $J_f$ is then distributed as $\mu$. As a function of $t=J_f$, each $\Hc_1^{\pm}(t)$ is the minimum of a line of slope $-1$ and a line of slope $+1$ (as in Lemma~\ref{lem:anticonc}), so $Y_1(t)=\min(\alpha-t,\beta+t)$ for some $\alpha,\beta$ and takes each value at most twice (Lemma~\ref{lem:tent}). As $\mu$ is atomless, $Y_1$ is not a.s.\ constant given the other couplings, so $\Var(Y_1-e_\infty d_1\mid G_1=0,(J_{f'})_{f'\ne f})>0$, and by the law of total variance $\Var(Y-e_\infty d)\ge\nu(G=0)\,\E[\Var(Y\mid G=0,(J_{f'})_{f'\ne f})]>0$.

\emph{Other end conditions.} With an end condition on $C_1\cup C_n$ independent of $J$, the ground-state energy is the minimum, over the signs of the forced columns, of the sum of the piece energies, the segment energies $\Hc_i^{s_is_{i+1}}$ and the $\kappa$'s. The choice without exceptions gives an upper bound, and replacing each segment energy by $\min(\Hc_i^+,\Hc_i^-)$ gives a lower bound; the two bounds differ from $\Hc_n$ only in the end pieces (now including the edges of $C_1$ and $C_n$), whose energies lie between $\pm\sum|J_f|$ over the piece. So the difference to $\Hc_n$ is at most $2\sum|J_f|$ over the two pieces, which is $o_P(\sqrt n)$.
For the ring $R_n$, with columns identified with $\{1,\dots,n\}$ and the same forced columns, the segments $1,\dots,N(n)$ are as before and the remaining edges form a wrap-around region (left piece, right piece and seam edges). The same upper and lower bounds show that the ring energy differs from $\Hc_n$ by at most $2\sum|J_f|$ over this region, again $o_P(\sqrt n)$.
\end{proof}

\subsection{Forcing with a field; proof of Theorem D\texorpdfstring{$'$}{'}}

Write the model of Theorem~D$'$ as the strip $\{1,\dots,n\}\times\Lambda$ with $\Lambda=\{1,\dots,k\}$ a path: column $j$ is $\{j\}\times\Lambda$ and the face field $h_j$ acts on the site $(j,1)$ (the site $(1,j)$ of \cite{WZC}).

\begin{lemma}[Field forcing]\label{lem:field}
Let $\ell=2k+2$, $b=2\ell+1$, $a>(4k+1)\eta>0$, and $A>2k(a+\eta)+\eta$. Suppose that on the columns $Z=[x_0-\ell,x_0+\ell]$ all couplings of edges inside $Z\times\Lambda$ lie in $(a-\eta,a+\eta)$ and all fields $h_x$, $x\in Z$, lie in $(A-\eta,A+\eta)$. Let $I=(x_0-\ell,x_0+\ell)$. Then every configuration that is locally minimal on $I\times\Lambda$ for the energy with field is $+$ on $C_{x_0}$, and every configuration that is locally minimal on $I\times\Lambda$ for the energy without field is constant on $C_{x_0}$.
\end{lemma}

\begin{proof}
The second claim is Lemma~\ref{lem:zone}, since $\ell\ge2k+1$ and $\eta<a/(4k+1)$.
For the first, all couplings and fields in $Z$ are positive.
\emph{Step A: every field site $(x,1)$, $x\in I$, is $+$.} Otherwise let $Q$ be the cluster of $-$ sites of $I\times\Lambda$ containing it. Flipping $Q$ gains at least $2(A-\eta)$ from the field at that site, does not increase the energy of the edges inside $I\times\Lambda$ or of the other fields in $Q$, and changes the at most $2k$ edges from $I\times\Lambda$ to $C_{x_0\pm\ell}$ by at most $2(a+\eta)$ each. The change is at most $-2(A-\eta)+4k(a+\eta)<0$, a contradiction.
\emph{Step B: $C_{x_0}$ is $+$.} Otherwise let $Q$ be the cluster of $-$ sites of $I\times\Lambda$ containing a $-$ site of $C_{x_0}$; by Step A it contains no field site. If $Q$ does not meet the columns $x_0\pm(\ell-1)$, all its neighbours lie in $I\times\Lambda$ and are $+$, so every edge of $\partial Q$ is unsatisfied, and flipping $Q$ lowers the energy. If $Q$ meets column $x_0+\ell-1$ (or $x_0-\ell+1$), then, being connected, it meets each of the $\ell$ columns from $x_0$ to there; in each of them the field site is $+$ and not in $Q$, so by connectedness of $\Lambda$ there is an unsatisfied column edge of $\partial Q$ in that column. Flipping $Q$ then changes the energy by at most $-2\ell(a-\eta)+4k(a+\eta)=-4a+(8k+4)\eta<0$, since $a>(2k+1)\eta$. Either way we reach a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~D$'$]
Use blocks of width $b=4k+5$ and let the block event $F^*_m$ require all couplings inside the block to lie in $(a-\eta,a+\eta)$ and all fields on its columns to lie in $(A-\eta,A+\eta)$, with $a,\eta,A$ as in Lemma~\ref{lem:field}; this is a product event of positive probability for Gaussian variables.
Lemma~\ref{lem:renewal} holds verbatim for these blocks, the segment data now including the fields on the columns of $S_i$ and on $c_{i+1}$.
Let $c_1<c_2<\cdots$ be the forced columns of blocks in $[1,\infty)$ and $N(n)$ as in the proof of Theorem~\ref{thm:D}.
By Lemma~\ref{lem:field}, the ground state of the system with field is $+$ on each $C_{c_i}$ with block in $\{1,\dots,n\}$, and the free ground state is constant there.

With field, the segments are therefore decoupled: on $E_i$ the ground state is the minimizer with $+$ on both forced columns, with energy
\[
\Hc_i^{\mathrm{fix}}:=\min\Big\{H_{c_i,c_{i+1}}(\zeta)-\sum_{x=c_i+1}^{c_{i+1}-1}h_x\zeta_{(x,1)}:\ \zeta\equiv+\text{ on }C_{c_i}\cup C_{c_{i+1}}\Big\}.
\]
Without field there are no exceptions (Lemma~\ref{lem:chain}(c)), and the energy on $E_i$ is $\min(\Hc_i^+,\Hc_i^-)$. The column edges of a forced column have the same energy in both systems, and the field at $c_{i+1}$ contributes $-h_{c_{i+1}}$ with field. Hence
\[
\Delta\Hc_{k,n}=\sum_{i=1}^{N(n)}D_i+\big(\mathcal L^{\mathrm{fix}}-\mathcal L\big)-h_{c_1}+\big(\mathcal R^{\mathrm{fix}}_n-\mathcal R_n\big),\qquad D_i:=\Hc_i^{\mathrm{fix}}-\min(\Hc_i^+,\Hc_i^-)-h_{c_{i+1}},
\]
with the end pieces as in the proof of Theorem~\ref{thm:D}. The pairs $(d_i,D_i)$ are i.i.d., $\E D^2<\infty$, and the remainders are $o_P(\sqrt n)$ by the argument given there. Lemma~\ref{lem:anscombe} yields the theorem with $\delta_k:=\E D/\E d$ and $s_k^2:=\Var(D-\delta_kd)/\E d$.

For $s_k^2>0$, condition on $G_1=0$ and on all variables of segment $1$ except the field $h_x$ at a column $x$ strictly between $c_1$ and $c_2$; given the block event, $h_x$ has the Gaussian law restricted to $(A-\eta,A+\eta)$, which has a density. The free energies do not involve $h_x$, and $\Hc_1^{\mathrm{fix}}$, as a function of $t=h_x$, is $\min(R_+-t,R_-+t)$, where $R_\pm$ is the minimal energy without the term of $h_x$ over admissible $\zeta$ with $\zeta_{(x,1)}=\pm1$. By Lemma~\ref{lem:tent}, $D_1$ is not a.s.\ constant given the other variables, and $\Var(D-\delta_kd)>0$ follows as in the proof of Theorem~\ref{thm:D}.
\end{proof}

\appendix

\section{Three elementary facts}\label{app:facts}

\begin{lemma}\label{lem:unif}
Let $X$ be a real random variable with distribution function $\mathsf F$. Then $\Pp(\mathsf F(X)\le u)\le u$ for $u\in[0,1]$, and $\E(1-\mathsf F(X))^n\le1/(n+1)$ for $n\ge0$.
\end{lemma}

\begin{proof}
The set $\{x:\mathsf F(x)\le u\}$ is $\emptyset$, $\R$, or an interval $(-\infty,x_u)$ or $(-\infty,x_u]$. In the last two cases its probability is $\lim_{x\uparrow x_u}\mathsf F(x)\le u$ or $\mathsf F(x_u)\le u$; if it is $\R$, then $u\ge\sup\mathsf F=1$. Writing $U:=\mathsf F(X)$ and $(1-U)^n=\int_U^1n(1-w)^{n-1}\,\dd w$ for $n\ge1$,
\[
\E(1-U)^n=\int_0^1n(1-w)^{n-1}\Pp(U\le w)\,\dd w\le\int_0^1n(1-w)^{n-1}w\,\dd w=\frac1{n+1}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:tent}
For real $\alpha,\beta$, the function $t\mapsto\min(\alpha-t,\beta+t)$ takes each value at most twice. Consequently, if $T$ has an atomless law, then $\min(\alpha-T,\beta+T)$ has an atomless law and positive variance (when finite).
\end{lemma}

\begin{proof}
The function is strictly increasing for $t<(\alpha-\beta)/2$ and strictly decreasing for $t>(\alpha-\beta)/2$.
\end{proof}

\begin{lemma}\label{lem:positive}
Under \hG, $\Pp(\Ev_L)>0$ for every $L\ge1$.
\end{lemma}

\begin{proof}
Let $a:=\delta_0/2$, $\eta:=\delta_0/4$ and $r_0:=\delta_0/(8k)$, and consider the event that $J_f\in(a-\eta,a+\eta)$ for every edge $f$ of $V_L$ other than the $k$ edges $h_{0,u}$, $u\in\Lambda$, and $J_{h_{0,u}}\in(0,r_0)$ for all $u$. Under (G) it has positive probability, and on it all couplings of $V_L$ are positive.
The excess energy of a configuration, $H_{V_L}(\sigma)+\sum_{f\in E(V_L)}|J_f|=2\sum_{f\text{ unsatisfied}}|J_f|$, vanishes for $\sigma\equiv+$, which is therefore the ground state for $\gamma^1\equiv+$; there $e_0$ is satisfied.
For $\gamma^2:=(+$ on $C_{-L}$, $-$ on $C_L)$, every row contains an unsatisfied horizontal edge. The configuration $\xi$ that is $+$ on the columns $\le0$ and $-$ on the columns $\ge1$ has excess $2\sum_uJ_{h_{0,u}}<2kr_0<2(a-\eta)$, while any configuration with an unsatisfied edge other than the $h_{0,u}$ has excess at least $2(a-\eta)$. So the ground state for $\gamma^2$ leaves exactly the edges $h_{0,u}$ unsatisfied, and $e_0$ is unsatisfied there.
\end{proof}


\begin{thebibliography}{99}

\bibitem{An}
F.~J. Anscombe.
\newblock Large-sample theory of sequential estimation.
\newblock \emph{Proc. Cambridge Philos. Soc.}, 48(4):600--607, 1952.
\newblock \href{https://doi.org/10.1017/S0305004100076386}{doi:10.1017/S0305004100076386}.

\bibitem{AD}
L.-P. Arguin and M.~Damron.
\newblock On the number of ground states of the {E}dwards--{A}nderson spin glass model.
\newblock \emph{Ann. Inst. Henri Poincar\'e Probab. Stat.}, 50(1):28--62, 2014.
\newblock \href{https://doi.org/10.1214/12-AIHP499}{doi:10.1214/12-AIHP499}; arXiv:1110.6913v1 (page numbers refer to this version).

\bibitem{AH}
L.-P. Arguin and J.~Hanson.
\newblock On absence of disorder chaos for spin glasses on $\mathbb Z^d$.
\newblock \emph{Electron. Commun. Probab.}, 25:1--12, 2020.
\newblock \href{https://doi.org/10.1214/20-ECP311}{doi:10.1214/20-ECP311}; arXiv:1909.09860v1, titled \emph{Absence of disorder chaos for {I}sing spin glasses on $\mathbb Z^d$} (page numbers refer to this version).

\bibitem{CBM}
A.~C. Carter, A.~J. Bray, and M.~A. Moore.
\newblock Aspect-ratio scaling and the stiffness exponent $\theta$ for {I}sing spin glasses.
\newblock \emph{Phys. Rev. Lett.}, 88(7):077201, 2002.
\newblock \href{https://doi.org/10.1103/PhysRevLett.88.077201}{doi:10.1103/PhysRevLett.88.077201}; arXiv:cond-mat/0108050v1 (page numbers refer to this version).

\bibitem{Ch}
S.~Chatterjee.
\newblock Spin glass phase at zero temperature in the {E}dwards--{A}nderson model.
\newblock arXiv:2301.04112v6, 2026.

\bibitem{CKS}
W.-K. Chen, H.~Kim, and A.~Sen.
\newblock Disorder chaos in short-range, diluted, and {L}\'evy spin glasses.
\newblock \emph{Ann. Inst. Henri Poincar\'e Probab. Stat.}, 62(3):2199--2222, 2026.
\newblock \href{https://doi.org/10.1214/25-aihp1583}{doi:10.1214/25-aihp1583}; arXiv:2404.09409v4 (theorem numbers refer to this version).

\bibitem{KKLJH}
H.~G. Katzgraber, M.~K\"orner, F.~Liers, M.~J\"unger, and A.~K. Hartmann.
\newblock Universality-class dependence of energy distributions in spin glasses.
\newblock \emph{Phys. Rev. B}, 72(9):094421, 2005.
\newblock \href{https://doi.org/10.1103/PhysRevB.72.094421}{doi:10.1103/PhysRevB.72.094421}; arXiv:cond-mat/0506209.

\bibitem{Lo}
M.~Loebl.
\newblock Ground state incongruence in 2{D} spin glasses revisited.
\newblock \emph{Electron. J. Combin.}, 11(1):R40, 2004.
\newblock \href{https://doi.org/10.37236/1793}{doi:10.37236/1793}; arXiv:math/0312101v1 (page numbers refer to this version).

\bibitem{Me}
G.~Merlet.
\newblock A central limit theorem for stochastic recursive sequences of topical operators.
\newblock \emph{Ann. Appl. Probab.}, 17(4):1347--1361, 2007.
\newblock \href{https://doi.org/10.1214/105051607000000168}{doi:10.1214/105051607000000168}.

\bibitem{Re}
A.~R\'enyi.
\newblock On the asymptotic distribution of the sum of a random number of independent random variables.
\newblock \emph{Acta Math. Acad. Sci. Hungar.}, 8:193--199, 1957.
\newblock \href{https://doi.org/10.1007/BF02025242}{doi:10.1007/BF02025242}.

\bibitem{RdVHKO}
J.~A.~C. Resing, R.~E. de~Vries, G.~Hooghiemstra, M.~S. Keane, and G.~J. Olsder.
\newblock Asymptotic behavior of random discrete event systems.
\newblock \emph{Stochastic Process. Appl.}, 36(2):195--216, 1990.
\newblock \href{https://doi.org/10.1016/0304-4149(90)90091-6}{doi:10.1016/0304-4149(90)90091-6}.

\bibitem{WZC}
H.~Wang, K.~Zhu, and M.~Chueng.
\newblock Tangential surface pressures and boundary localization in disordered {E}dwards--{A}nderson models.
\newblock arXiv:2609.20266v1, 2026.

\end{thebibliography}
\end{document}